\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Orlov spectra of regular proper schemes},
 pdfauthor={Nuno Filipe Cardoso},
 pdfsubject={Generation times in triangulated categories},
 pdfkeywords={Orlov spectrum, Rouquier dimension, ultimate dimension, nilpotence, regular proper schemes, derived category}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]
\renewcommand{\thetheorem}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\newtheorem{introcorollary}[introtheorem]{Corollary}
\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rk}{\operatorname{rk}}

\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}
\newcommand{\D}{D^b}

\newcommand{\thick}{\operatorname{thick}}
\newcommand{\cl}[2]{\langle #1\rangle_{#2}}
\newcommand{\OSpec}{\operatorname{OSpec}}
\newcommand{\Rdim}{\operatorname{Rdim}}
\newcommand{\udim}{\operatorname{udim}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\RHomsh}{\mathbf{R}\mathcal{H}om}
\newcommand{\coh}{\operatorname{Coh}}

\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\RGamma}{\mathbf R\Gamma}
\newcommand{\Lf}{\mathbf L f}
\newcommand{\Rf}{\mathbf R f}

\newcommand{\T}{\mathcal T}
\newcommand{\testH}{\mathsf H}

\newcommand{\Qcat}{\mathcal Q}

\newcommand{\Bcat}{\mathcal B}

\newcommand{\kk}{\overline{k}}

\newcommand{\tens}{\otimes^{\mathbf L}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\bbN}{\mathbf Z_{\geq 0}}
\newcommand{\Zge}[1]{\mathbf Z_{\geq #1}}
\newcommand{\oc}{\OO_C}
\newcommand{\gHom}{\Hom^*}
\newcommand{\ssm}{\smallsetminus}
\newcommand{\sect}[1]{Section~\ref{#1}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\title{Orlov spectra of regular proper schemes}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
Let \(X\) be a nonempty regular proper scheme over a field.
We prove that its Orlov spectrum is an interval of integers,
unbounded precisely when some connected component has dimension
at least two or is a curve of genus at least two. This answers
Orlov's questions on gaps and boundedness for smooth projective
varieties. We compute the entire Orlov spectrum of every nonempty
regular projective scheme over an arbitrary field. In genus one
the ultimate dimension is two, three or four. For connected \(X\)
with unbounded spectrum, every nonzero object attains every
nonnegative integer as its level as the strong generator varies.
We also prove a categorical interpolation theorem for generation
times and levels.
\end{abstract}
\pagestyle{plain}
\setcounter{tocdepth}{1}
\begingroup
\normalsize
\setstretch{1.035}
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

In \cite{Rouquier}, Rouquier defined the dimension of a triangulated
category admitting a strong generator as its least generation time.
Orlov asked in \cite{Orlov} whether the set of finite generation times
is bounded and whether it has gaps. We answer both questions for
the bounded derived category of coherent sheaves on a nonempty
regular proper scheme over a field. We also determine the entire
Orlov spectrum of every nonempty regular projective scheme over
an arbitrary field.

\subsection{Orlov's questions on gaps and boundedness}\label{sec:notation}

For a nonempty scheme \(X\) of finite type over a field, we write
\(\D(X)=\D(\coh(X))\) for the bounded derived category of coherent
sheaves on \(X\). Let \(G\in\D(X)\). For each integer \(a\ge0\)
denote by \(\cl Ga\) the full subcategory of direct summands of
objects \(F_{a+1}\) admitting distinguished triangles
\[
 F_{j-1}\longrightarrow F_j\longrightarrow P_j
     \longrightarrow F_{j-1}[1],\qquad 1\le j\le a+1,
\]
where \(F_0=0\) and each \(P_j\) is a finite direct sum of shifts
of \(G\). The first triangle identifies \(F_1\) with \(P_1\).
For \(j\ge2\), \(F_j\) is the cone of \(P_j[-1]\to F_{j-1}\).
Thus the index counts cones. In particular \(\cl G0\) consists
of the summands of finite sums of shifts of \(G\). The subcategories
are increasing, since a tower may be prolonged by an identity map.

The \emph{level} of \(0\ne E\in\D(X)\) with respect to \(G\) and the
\emph{generation time} of \(G\) are defined by
\begin{align*}
 \ell_G(E)&=\inf\{a\in\bbN\mid E\in\cl Ga\},\\
 \Theta(G)&=\sup_{E\ne0}\ell_G(E)
          =\inf\{a\in\bbN\mid\cl Ga=\D(X)\},
\end{align*}
where \(\inf\varnothing=+\infty\).
We call \(G\) a \emph{classical generator} if every nonzero object
has finite level with respect to \(G\), and a \emph{strong generator}
if \(\Theta(G)<+\infty\) \cite{BVdB,Rouquier}. Following Ballard,
Favero and Katzarkov \cite{BFK}, we call the set
\[
 \OSpec(X)=\{\Theta(G)\mid G\text{ is a strong generator of }\D(X)\}
\]
the \emph{Orlov spectrum} of \(X\). If it is nonempty, we define
the \emph{Rouquier dimension} and the \emph{ultimate dimension} by
\[
 \Rdim(X)=\min\OSpec(X),\qquad \udim(X)=\sup\OSpec(X).
\]
Thus \(\udim(X)=+\infty\) precisely when the spectrum is unbounded.
For every nonempty regular proper scheme over a field a strong generator
exists \cite{Neeman} (see Remark~\ref{rem:geometric}).
We abbreviate generation time to \emph{time} and vector bundle to
\emph{bundle}.

\Needspace{14\baselineskip}
\subsection{The interval theorem for regular proper schemes}

Let \(C\) be a connected regular proper curve over a field \(k\).
Write \(k_C=H^0(C,\OO_C)\) for its field of constants and
\(g(C)=\dim_{k_C}H^1(C,\OO_C)\) for its genus.
We take degrees, rational points and geometric properties of \(C\)
over \(k_C\). This convention leaves the scheme and its derived
category unchanged. It matters over imperfect fields, where a
regular curve can become nonreduced after extending scalars.

We show that whenever a time \(m>\Rdim(X)\) occurs, so does \(m-1\).
We also determine when the spectrum is bounded.

\Needspace{7\baselineskip}
\linkintroto{thm:interval}
\begin{introtheorem}[The interval theorem]\label{thm:interval}
Let \(X\) be a nonempty regular proper scheme over a field.
Its Orlov spectrum is the interval of integers
\[
                 \OSpec(X)=[\Rdim(X),\udim(X)]\cap\Z.
\]
Moreover, \(\udim(X)=+\infty\) if and only if some connected component
of \(X\) has dimension at least two or is a curve of genus at least two.
\end{introtheorem}

For connected schemes the results are as follows. Theorem~\ref{thm:one}
determines \(\udim(C)\) for every curve \(C\) of genus one, including
those without rational points.
\Needspace{9\baselineskip}
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Connected regular proper \(X\) & \(\OSpec(X)\) & Proof\\
\midrule
Dimension zero & \(\{0\}\) & Below\\
Curve of genus zero & \(\{1,2\}\) & Proposition~\ref{prop:zero}\\
Curve of genus one & \(\{1,\ldots,\udim(C)\}\) & Theorem~\ref{thm:one}\\
Curve of genus at least two & \(\Zge{1}\) & Theorem~\ref{thm:curve}\\
Dimension at least two & \(\Zge{\Rdim(X)}\) & Theorem~\ref{thm:high}\\
\bottomrule
\end{tabular}
\end{center}

In genus one let \(I\) be the greatest common divisor of the degrees
of the closed points. Outside characteristic two, \(\udim(C)\) is
\(4,3,2\) according as \(I=1\), \(I=2\) or \(I\ge3\).
In characteristic two even elliptic curves over the same field
can have different spectra. For a smooth curve of index one or two, the answer depends on
whether its Jacobian has a nonidentity point of order two over a
separable closure. For a geometrically nonreduced curve of larger index
we give a finite test on two spaces of sections.

\begin{mainproof}{Theorem}{thm:interval}
A connected regular proper scheme of dimension zero is the spectrum
of a field, so every strong generator has time zero. For positive
dimension use the four connected results in the table, proved in
Sections~\ref{sec:proper}--\ref{sec:one}. In the two unbounded cases
the argument gives a ray beginning at the Rouquier dimension even
before we identify that dimension.

Write \(X=\coprod_i X_i\) for the finite decomposition into connected
components. A strong generator is a tuple of strong generators \(G_i\),
and
\[
            \Theta_X((G_i)_i)=\max_i\Theta_{X_i}(G_i).
\]
Projection preserves towers. Conversely each \(G_i\), extended by zero,
is a summand of the tuple, and towers can be added after inserting
zero layers to equalize their lengths. It follows that
\[
  \Rdim(X)=\max_i\Rdim(X_i),\qquad \udim(X)=\max_i\udim(X_i).
\]
Vary the generator on a component of largest ultimate dimension
and keep the others at their minima. This gives every integer
between the two endpoints.
\end{mainproof}

If the spectrum is unbounded, the levels \(\ell_G(E)\) can be
arbitrarily large as \(G\) and \(E\) vary. For connected \(X\)
we can even fix \(E\ne0\).

\linkintroto{thm:pointed}
\begin{introtheorem}[Levels of a prescribed object]\label{thm:pointed}
Let \(X\) be connected, regular and proper over a field, with
\(\dim X\ge2\) or with \(\dim X=1\) and \(g(X)\ge2\).
For every \(0\ne E\in\D(X)\) one has
\[
            \{\ell_G(E): G\text{ is a strong generator of }\D(X)\}
                     =\bbN .
\]
\end{introtheorem}

For example, fix a skyscraper sheaf \(k(z)\) on a smooth connected
complex projective curve \(C\). If \(g(C)\ge2\), then for every
\(m\ge0\) some strong generator \(G\) satisfies \(\ell_G(k(z))=m\).
In genera zero and one the possible levels are exactly zero through
two and zero through four, respectively
(see \sect{sec:point-levels}).

The hypothesis of connectedness is necessary. The disjoint union
of a regular proper curve of genus at least two with \(\Spec k\)
has unbounded spectrum, yet the skyscraper sheaf of the isolated
point has level zero for every strong generator. Indeed, the
restriction of any such generator to the point is a nonzero
complex of vector spaces and contains a shift of \(k\) as a summand.

\Needspace{10\baselineskip}
\subsection{The spectrum of a regular projective scheme}\label{sec:projective}

Orlov conjectured that the Rouquier dimension of a smooth
quasi-projective scheme equals its dimension
\cite[Conjecture~10]{Orlov}. In \cite[Theorem~1.1]{CardosoII}
we proved a stronger statement for regular quasi-projective
varieties over an arbitrary field. In its scheme form
\cite[Corollary~1.2]{CardosoII}, the result gives a single
vector bundle \(V\) on any nonempty regular quasi-projective
scheme \(Z\) over a field such that
\[
   \Theta_{\D(U)}(V|_U)=\Rdim(U)=\dim U
   \qquad\text{for every nonempty open }U\subseteq Z.
\]

This supplies the lower endpoint in the projective case. It applies
to every connected regular proper curve, since any closed point is
an ample Cartier divisor \cite[Tag 0B5X]{Stacks}. The interval
argument in higher dimension does not require an ample line bundle.

\Needspace{13\baselineskip}
\linkintroto{cor:projective}
\begin{introcorollary}[The projective case]\label{cor:projective}
Let \(X\) be a nonempty regular projective scheme over an arbitrary
field. Then
\[
                 \OSpec(X)=[\dim X,\udim(X)]\cap\Z.
\]
The ultimate dimension is infinite if some connected component
has dimension at least two or is a curve of genus at least two.
Otherwise \(\udim(X)\) is the largest of the ultimate dimensions
of the components. These are zero for a point, two for a curve of
genus zero and \(\udim(C)\) as given by Theorem~\ref{thm:one}
for a curve \(C\) of genus one.
\end{introcorollary}

\begin{mainproof}{Corollary}{cor:projective}
By \cite[Corollary~1.2]{CardosoII} the minimum is \(\dim X\).
Theorem~\ref{thm:interval} and the formula for connected components
in its proof give the other endpoint and every intervening integer.
\end{mainproof}

In particular, for a smooth connected complex projective variety
of dimension \(n\) we obtain
\[
 \OSpec(X)=
 \begin{cases}
 \{0\}       & n=0,\\
 \{1,2\}     & X\simeq\PP^1,\\
 \{1,2,3,4\} & X\text{ is an elliptic curve},\\
 \Zge{n}     & n\ge2\text{ or }X\text{ is a curve of genus at least two}.
 \end{cases}
\]

For smooth projective curves of positive genus Orlov had already
constructed a bundle of time one \cite[Theorem~6]{Orlov}.
He computed the spectrum \(\{1,2\}\) of the split projective line
\cite[Proposition~15]{Orlov}. Proposition~\ref{prop:zero} includes
nonsplit conics. For projective
spaces and smooth quadrics, Rouquier \cite[Examples~7.7--7.8]{Rouquier}
used the constructions of Beilinson \cite{Beilinson} and Kapranov
\cite{Kapranov}. Further cases include Hirzebruch surfaces \cite{BF} and smooth
projective toric varieties \cite{FaveroHuang,HHL}.

One difficulty is to choose the generator once and for all.
Olander \cite[Theorem~4]{Olander} showed that on a regular
quasi-projective \(X\) the powers of an ample line bundle
suffice to build each object in at most \(\dim X\) cones, but
the powers may depend on the object. If \(X\) is quasi-affine,
the structure sheaf alone suffices \cite{OlanderQA}.

As for the full spectrum, Orlov \cite[Proposition~16]{Orlov}
showed that on a smooth projective curve of positive genus with
two distinct rational points the times \(1,2\) and at least one
larger time occur. Ballard, Favero
and Katzarkov computed the spectrum of a smooth proper genus-one
curve over an algebraically closed field of characteristic zero
\cite[Theorem~6.6]{BFK}
and recorded an independent calculation by Orlov
\cite[before Theorem~1.20]{BFK}. In our proof the time four on a
complex elliptic curve comes from the ramification of a pencil
of degree two.

One can also ask which of these times are attained by vector
bundles. For complex projective spaces and smooth quadrics of
dimension at least two, and for Hirzebruch surfaces, the ladder
construction of \cite{CardosoLadder} realizes every time at least
the dimension in this way.

\Needspace{8\baselineskip}
\subsection{Strategy of the proof and related work}

In unpublished joint work, Matthew Ballard and Anirban Bhaduri
have proved that the Orlov spectrum is unbounded for smooth
connected complex projective varieties of dimension at least two
and for curves of genus at least two. I thank Matthew Ballard for
communicating their result to me in advance of its planned public
release, while my own investigation of unboundedness was under way.

We give independent proofs in both cases. They apply to
connected regular proper schemes over arbitrary fields and
give arbitrarily large levels for each prescribed nonzero
object. The passage from unboundedness to the absence of gaps
is entirely categorical.

\Needspace{9\baselineskip}
\linkintroto{thm:interpolation}
\begin{introtheorem}[Categorical interpolation]\label{thm:interpolation}
Let \(\T\) be a nonzero idempotent-complete linear triangulated
category over a field with a strong generator. Suppose the
total graded Hom space \(\bigoplus_{i\in\Z}\Hom(E,F[i])\) is
finite-dimensional for every \(E,F\in\T\). Put \(r=\Rdim(\T)\).
If \(b>r\) is an integer and some strong generator has time
at least \(b^2\), then
\[
                    \{r,r+1,\ldots,b\}\subseteq\OSpec(\T).
\]
\end{introtheorem}

Thus if a single integer \(b>r\) is missing, then
\(\udim(\T)\le b^2-1\). An unbounded spectrum therefore contains
every integer from \(r\) onwards.

Gaps do occur in other triangulated categories. For example,
the singularity category of \(\C[u]/(u^8)\) has spectrum
\(\{0,1,3\}\) \cite[Theorem~4.14]{BFK}. This category is
two-periodic. Every nonzero object is isomorphic to each of its
even shifts, so the finiteness hypothesis above fails.

For the interpolation theorem, fix a strong generator \(G\)
of time at least \(b^2\). Among the strong generators of time
less than \(b\), choose \(H\) minimizing \(\ell_G(H)\).
The tower construction in \sect{sec:cat} produces a strong
generator \(B\) with
\(\ell_G(B)<\ell_G(H)\), so \(\Theta(B)\ge b\) by minimality.
The essential step is to combine certain consecutive extensions
whose boundary morphisms vanish. This gives
\(\cl H{b-1}\subseteq\cl Bb\) and hence \(\Theta(B)=b\).

For \(X\) as in Theorem~\ref{thm:pointed}, fix a closed point
\(z\). Given \(\nu\ge1\), we construct a strong generator \(G\)
and a cohomological functor \(\testH^*\) to graded \(k[t]\)-modules.
Writing \(e_{\testH}(F)\) for the least \(a\) such that
\(t^a\testH^*(F)=0\), we arrange that
\[
                 e_{\testH}(k(z))\ge \nu\,e_{\testH}(G)>0.
\]
Subadditivity of the exponent in distinguished triangles gives
\(\ell_G(k(z))\ge\nu-1\). A Koszul complex then gives unbounded
levels for every object whose support contains \(z\).

The difficulty is to find enough objects of small exponent
to generate. In \sect{sec:nil} we reduce this problem to
realizing two prescribed operators on a finite-dimensional
\(k[t]\)-module. It suffices to realize them in the Verdier
quotient by the kernel of \(\testH^*\).

There are two geometric sources for these operators. In
dimension at least two we use the three quadratic monomials
in two local parameters. One gives the identity, leaving two
for the prescribed operators (\sect{sec:proper}). On a curve
we use two independent classes in \(H^1(\OO_C)\) as coefficients
in the transition matrix of a vector bundle
(\sect{sec:higher-genus}). Here the hypothesis on the genus
enters the proof.

For the bounded cases it suffices to study two summands of a
generator. In genus zero, evaluation from a single bundle leaves a
category generated by one more bundle. In genus one, rank and degree
bound the number of successive evaluations. To decide sharpness we
compute the resulting maps. For a pencil of degree two the obstruction
is visible on a doubled fibre, where the quotient onto the residue
field does not split. At higher index a double cover in the opposite
direction leads to the test on sections in \sect{sec:one}.

Sections~\ref{sec:proper} and~\ref{sec:higher-genus} can be read
independently once Proposition~\ref{prop:criterion} and
Lemma~\ref{lem:detect} have been established. Readers interested in curves of genus
zero or one may pass directly from \sect{sec:towers} to
Sections~\ref{sec:zero} and~\ref{sec:one}.

\section{Categorical interpolation}\label{sec:cat}

Let \(\T\) satisfy the assumptions of Theorem~\ref{thm:interpolation}.
The main step of its proof is to show that if \(H\in\cl Gm\)
and \(\cl Hs=\T\), with \(0\le s<m\), then there is an object
\(B\in\cl G{m-1}\) satisfying \(\cl B{s+1}=\T\).

\subsection{Generation times, levels and towers}\label{sec:towers}

Let \(\T\) be a nonzero idempotent-complete \(k\)-linear triangulated
category over a field \(k\). We write
\(\Hom^i(E,F)=\Hom(E,F[i])\) and
\(\Hom^*(E,F)=\bigoplus_{i\in\Z}\Hom^i(E,F)\).

\Needspace{13\baselineskip}
\begin{definition}\label{def:levels}
A tower of \(r\) layers from \(G\) is a sequence
\[
  0=X_0\longrightarrow X_1\longrightarrow\cdots\longrightarrow X_r
\]
whose successive cones are finite direct sums of shifts of \(G\).
These cones are the layers of the tower. For \(a\ge0\), let
\(\cl Ga\) consist of the direct summands of endpoints of towers
of \(a+1\) layers. We also put \(\cl G{-1}=\{0\}\), corresponding
to the empty tower.
The definitions in \sect{sec:notation} apply in \(\T\), with
\(\Theta_{\T}(G)\) or \(\Theta(G)\) for the generation time.
The Orlov spectrum \(\OSpec(\T)\) is the set of generation times of
strong generators. When this set is nonempty, its minimum is the
Rouquier dimension \(\Rdim(\T)\) and its supremum is the ultimate
dimension \(\udim(\T)\).
\end{definition}

The first layer \(X_1\) is already a sum of shifts of \(G\).
The remaining \(a\) triangles count the cones. Thus for
\(E\ne0\) and \(a,t\ge0\),
\[
 E\in\cl Ga\ \Longleftrightarrow\ \ell_G(E)\le a,\qquad
 \Theta(G)\le t\ \Longleftrightarrow\ \cl Gt=\T.
\]
This is the convention of \cite[Section~2]{BFK} and \cite{CardosoII}.
Rouquier \cite[Section~3.1]{Rouquier} indexes the subcategories
by the number of layers. The level in \cite{ABIM} also counts
layers, so for a nonzero object it is one more than ours.

Two rules govern the lengths of towers. In a triangle
\(A\to E\to B\to A[1]\) we can concatenate towers for \(A\)
and \(B\) to obtain one for \(E\). In other words,
\[
          A\in\cl Ga,\quad B\in\cl Gb
          \quad\Longrightarrow\quad E\in\cl G{a+b+1}.
\]
For endpoints of towers this follows by applying the octahedral
axiom successively to the layers of \(B\). To allow summands,
extend the boundary map by zero on the complements. This also
shows that we may take summands at any stage.

It follows that we may substitute a tower from \(G\) for each
layer of a tower from \(H\). This time the lengths multiply,
\begin{equation}\label{eq:substitution}
 H\in\cl Gb
 \quad\Longrightarrow\quad
 \cl Ha\subseteq\cl G{(a+1)(b+1)-1}.
\end{equation}
Together these rules show that \(\thick(G)\), the smallest thick
subcategory containing \(G\), is \(\bigcup_a\cl Ga\). If it is
all of \(\T\), we say that \(G\) \emph{classically generates} \(\T\), or simply
that it generates \(\T\). In a category with a strong generator
\(H\), every classical generator
\(G\) is strong. Indeed, \(H\) lies in \(\cl Gb\) for some \(b\),
so we can apply \eqref{eq:substitution} with \(a=\Theta(H)\).

\subsection{Cutting a tower and pairing successive layers}

A cut in a tower ending at \(H\) gives a triangle
\(P\to H\to Q\to P[1]\). Applying this decomposition, with shifts
and finite sums, to the \(s\) layers of a tower from \(H\) gives a
tower with \(2s\) layers. If the extensions at the \(s-1\) junctions
between consecutive pairs split, each such pair of adjacent terms
can be replaced by their direct sum, leaving \(s+1\) layers.

Consider an extension of \(H\) by \(H\) with boundary
\(f:H\to H[1]\). We choose the cuts in reverse order.
Once the cut \(P_1\to H\to Q_1\) for the final layer is fixed,
we can adapt the cut \(P_2\to H\to Q_2\) for the preceding layer
to it. In order of construction
the layers should then be
\[
       (H,H)\ \leadsto\ (P_2,Q_2,P_1,Q_1)\
            \leadsto\ (P_2,Q_2\oplus P_1,Q_1).
\]
The last step is possible if the middle extension splits.
Its boundary is the composite
\[
              P_1\longrightarrow H\xrightarrow{f}H[1]
                         \longrightarrow Q_2[1].
\]
Thus we can make one choice that works for every \(f\) by
requiring every map \(P_1\to H[1]\) to factor through
\(P_2[1]\to H[1]\). This explains both the order of the cuts
and the use of evaluation in the proof below.

\Needspace{9\baselineskip}
\begin{lemma}[Shortening a tower]\label{lem:shorten-tower}
Suppose \(H\in\cl Gm\), \(m\ge1\), and total graded Hom spaces
are finite-dimensional. There is a single \(B\in\cl G{m-1}\)
such that
\[
               \cl Hs\subseteq\cl B{s+1}\qquad (0\le s<m).
\]
\end{lemma}

\begin{proof}
Since adding a summand to \(H\) only enlarges \(\cl Hs\), we
may assume that \(H\) is the endpoint of a tower from \(G\),
\(0=U_0\to U_1\to\cdots\to U_{m+1}=H\). Write \(h_a:U_a\to H\)
for the composite from stage \(a\).

\emph{Choosing the cuts.}
Starting with \(P_0=0\), we construct triangles
\[
        P_a\xrightarrow{u_a}H\xrightarrow{v_a}Q_a\to P_a[1]
                      \qquad(1\le a\le m).
\]
Once \(P_{a-1}\) is known, evaluate a homogeneous basis of
\(\Hom^*(P_{a-1},H)\). This gives a map \(L_a\to H\) from a
finite sum of shifts of \(P_{a-1}\), by the hypothesis on graded
Hom spaces. Take \(P_a=U_a\oplus L_a\), with \(u_a\)
given by \(h_a\) and evaluation.
Every map from a shift of \(P_{a-1}\) to \(H\) now factors
through \(u_a\). Equivalently,
\begin{equation}\label{eq:adjacent-vanishing}
            \Hom^*(P_{a-1},H)\xrightarrow{(v_a)_*}
                       \Hom^*(P_{a-1},Q_a)
              \quad\text{is zero}.
\end{equation}

By induction \(L_a\in\cl G{a-2}\) and \(P_a\in\cl G{a-1}\).
For \(a=1\) we have \(L_1=0\).
To bound the level of \(Q_a\), apply the octahedral axiom to
\(U_a\to P_a\to H\).
It gives a triangle
\[
         \Cone(h_a)\longrightarrow Q_a\longrightarrow
                        L_a[1]\longrightarrow\Cone(h_a)[1].
\]
The tail of the original tower builds \(\Cone(h_a)\) in \(m+1-a\)
layers. Thus \(Q_a\) takes at most \((m+1-a)+(a-1)=m\) layers,
and we may take
\[
                    B=\bigoplus_{a=1}^{m}(P_a\oplus Q_a)
                      \ \in\ \cl G{m-1}.
\]

\emph{Splitting the adjacent extensions.}
Take \(0\le s<m\) and put \(r=s+1\). A tower of \(r\) layers
from \(H\) needs only the first \(r\le m\) cuts.
Number its layers from the end, so that the last layer uses
the first cut. Starting with \(Z_{r+1}=0\) and ending at \(Z_1\),
we have triangles
\[
       Z_{a+1}\longrightarrow Z_a\longrightarrow H_a
        \longrightarrow Z_{a+1}[1]\qquad(1\le a\le r).
\]
Each \(H_a\) is a sum of shifts of \(H\). Apply the same shifts
and sums to the \(a\)-th cut to obtain \(P'_a\to H_a\to Q'_a\).
If \(Y_a\) is the fibre of \(Z_a\to H_a\to Q'_a\), the octahedral
axiom refines the step \(Z_{a+1}\to Z_a\) into
\[
 Z_{a+1}\longrightarrow Y_a\longrightarrow Z_a
                     \qquad\text{with cones }P'_a,\ Q'_a.
\]

We can now omit every intermediate \(Z_{a+1}\). Indeed, for
\(a<r\) the cone of \(Y_{a+1}\to Z_{a+1}\to Y_a\) is an
extension of \(P'_a\) by \(Q'_{a+1}\) with boundary, up to sign,
\[
 P'_a\longrightarrow Z_{a+1}[1]\longrightarrow
                       H_{a+1}[1]\longrightarrow Q'_{a+1}[1].
\]
The last arrow kills the composite of the first two by
\eqref{eq:adjacent-vanishing} applied entry by entry. Hence
the tower \(0\to Y_r\to\cdots\to Y_1\to Z_1\) starts with
\(P'_r\), has \(r-1\) intermediate layers \(Q'_{a+1}\oplus P'_a\),
and ends with \(Q'_1\). These \(r+1=s+2\) layers all belong
to \(\cl B0\), giving membership in \(\cl B{s+1}\).
\end{proof}

\subsection{The interpolation theorem}\label{sec:cut-proof}

The same \(B\) works for every object built from \(H\) in
at most \(m\) layers. We can therefore treat the level of
one object and the generation time of the whole category in
a single argument. For a nonempty class \(\mathcal S\) of
nonzero objects put
\[
              c_{\mathcal S}(H)=\sup_{E\in\mathcal S}\ell_H(E).
\]
The two cases of interest are \(\mathcal S=\{E\}\) and
\(\mathcal S=\T\setminus\{0\}\).

\Needspace{13\baselineskip}
\begin{proposition}\label{prop:interpolate}
Suppose all total graded Hom spaces of \(\T\) are finite-dimensional.
Let \(b\ge1\) be an integer. If two strong generators \(H_0,G\)
satisfy
\[
                  c_{\mathcal S}(H_0)<b,\qquad
                  c_{\mathcal S}(G)\ge b^2,
\]
then there is a strong generator \(B\) with \(c_{\mathcal S}(B)=b\).
The first inequality means that \(\mathcal S\subseteq\cl{H_0}{b-1}\).
\end{proposition}

\begin{proof}
Among the strong generators \(H\) with
\(\mathcal S\subseteq\cl H{b-1}\), minimize \(m=\ell_G(H)\).
There is at least one candidate, \(H_0\). If \(m<b\), substitution
gives \(\mathcal S\subseteq\cl G{b(m+1)-1}\subseteq\cl G{b^2-1}\),
contrary to \(c_{\mathcal S}(G)\ge b^2\).

Thus \(b-1<m\), and Lemma~\ref{lem:shorten-tower} gives
\(B\in\cl G{m-1}\) with
\[
            \mathcal S\subseteq\cl H{b-1}\subseteq\cl Bb .
\]
Taking \(s=0\) in the lemma gives \(H\in\cl B1\), so \(B\) is strong.
By minimality of \(m\) we cannot have
\(\mathcal S\subseteq\cl B{b-1}\). Thus \(c_{\mathcal S}(B)=b\).
\end{proof}

\begin{mainproof}{Theorem}{thm:interpolation}
Take \(\mathcal S\) to consist of all nonzero objects and let \(H_0\)
be a generator of minimum time \(r\). For each \(r<j\le b\) the
given \(G\) has time at least \(j^2\), so
Proposition~\ref{prop:interpolate} supplies the time \(j\).
\end{mainproof}

\Needspace{8\baselineskip}
\subsection{How a missing time bounds the spectrum}\label{sec:bound}

The contrapositive of Theorem~\ref{thm:interpolation} gives
the following bound.

\begin{corollary}\label{cor:ray}
Under the assumptions of Theorem~\ref{thm:interpolation}, if
an integer \(b>r\) is absent from \(\OSpec(\T)\), then
\(\udim(\T)\le b^2-1\). In particular, if \(\udim(\T)=+\infty\),
then \(\OSpec(\T)=\Zge r\).
\end{corollary}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:levels}
Under the same assumptions, fix \(0\ne E\in\T\).
If the levels \(\ell_G(E)\) are unbounded as \(G\) ranges over
strong generators, they run through \(\bbN\).
\end{corollary}
\begin{proof}
For any strong generator \(G_0\), the object \(H_0=G_0\oplus E\)
is a strong generator with \(\ell_{H_0}(E)=0\). Given \(b\ge1\),
choose a strong generator \(G\) with \(\ell_G(E)\ge b^2\).
Apply Proposition~\ref{prop:interpolate} to \(H_0,G\) and
\(\mathcal S=\{E\}\).
\end{proof}

\begin{remark}\label{rem:geometric}
Both corollaries apply to the schemes in Theorem~\ref{thm:interval}.
By regularity every bounded coherent complex is perfect, so
\(\D(X)=\Perf(X)\). The bounded derived category of an abelian
category is idempotent complete
\cite[Corollary~2.10]{BalmerSchlichting}. Writing
\(E^\vee=\RHomsh(E,\OO_X)\) for the derived dual, we have
\[
             \Hom^*(E,F)=H^*(X,E^\vee\tens F),
\]
which is finite-dimensional in total by properness. Finally
a strong generator exists by Orlov's theorem
\cite[Theorem~3.27]{OrlovDG}, or by Neeman's criterion
\cite{Neeman} since \(X\) is separated and has a finite affine
cover by spectra of rings of finite global dimension.
\end{remark}

\Needspace{10\baselineskip}
\section{Nilpotence and lower bounds for generation time}\label{sec:nil}

A long tower for \(E\) gives an upper bound on its level. How
can we tell whether every tower for \(E\) must be long? For
modules there is a simple test. If \(t\) kills each quotient
of a filtration of length \(a\), then \(t^a\) kills the module.
More generally, if \(t^c\) kills each quotient, then \(t^{ac}\)
kills the module.

We shall use this observation to compare the orders of nilpotence
on an object and on a generator. The difficulty lies in finding
a generator on which the order is small. We recover such a
generator one summand at a time in a quotient category. The
maps we need erase one entry and exchange adjacent entries.
We shall see how to obtain all of them from just two operators.

Throughout this section \(\T\) has a strong generator. We no
longer need the finiteness assumption on graded Hom spaces.

\subsection{A cohomological test}

By a \emph{test} we mean a covariant cohomological functor
\(\testH^*\) from \(\T\) to graded \(k[t]\)-modules, where \(t\)
has degree zero. Thus \(\testH^j(E[1])=\testH^{j+1}(E)\), and
triangles give long exact sequences of \(k[t]\)-modules.
For instance, an endomorphism of an object \(P\) acts by
precomposition on \(\Hom^*(P,-)\) and so defines such a test.
We write \(\testH^j\) for the test in degree \(j\), reserving
\(H^j\) for ordinary cohomology.

The \emph{exponent} of \(E\) for this test is
\[
       e_{\testH}(E)=\inf\{a\in\bbN:t^a \testH^*(E)=0\}.
\]
It may be infinite, and is zero precisely when \(\testH^*(E)=0\).
The following estimate is closely related to lower bounds
obtained from ghosts \cite{Kelly,Christensen} and Loewy length
\cite{ABIM}.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:exponent}
For a triangle \(A\to B\to C\to A[1]\) we have
\(e_{\testH}(B)\le e_{\testH}(A)+e_{\testH}(C)\). In particular
\[
                 E\in\cl Ga\quad\Longrightarrow\quad
                 e_{\testH}(E)\le (a+1)e_{\testH}(G)\qquad(a\ge0).
\]
\end{lemma}
\begin{proof}
Suppose \(A,C\) have finite exponents \(p,q\), respectively.
Multiplication by \(t^q\) carries every class in \(\testH^*(B)\)
into the image of \(\testH^*(A)\), which \(t^p\) kills. This
proves the first assertion. The second follows by induction on the
\(a+1\) layers,
since shifts preserve the exponent and a finite direct sum has
the largest exponent of its summands.
\end{proof}

\subsection{Recovering a generator one summand at a time}

For a fixed nonzero \(E\) with finite positive exponent, the
preceding lemma gives
\[
            \ell_G(E)+1\ \ge\
                \frac{e_{\testH}(E)}{e_{\testH}(G)}
\]
whenever \(G\) is a strong generator of finite exponent.
The denominator is positive, since \(G\) generates \(E\).
Both exponents may grow as we vary the test. To force long
towers we need only make the numerator grow faster.

Fix an integer \(c\ge1\). We seek a strong generator of exponent
at most \(c\). It suffices that the objects of exponent at most
\(c\) generate \(\T\) as a thick subcategory. Indeed, only finitely
many of them are needed to build a given strong generator, and
their sum is then a strong generator of the required exponent.

Since all objects of exponent zero are available, we may carry
out the construction in the Verdier quotient
\[
                   q:\T\longrightarrow\Qcat=\T/\ker\testH^*.
\]
The test descends to \(\Qcat\), and a map becomes invertible
there precisely when it induces an isomorphism on the test.
In particular the exponent of an object is the same in either
category.

Fix \(T\in\T\) such that \(qT\) classically generates \(\Qcat\).
It suffices to build \(qT\) in \(\Qcat\) from objects of exponent
at most \(c\). Indeed, if \(\Bcat\) is their thick closure in \(\T\),
the quotient functor to \(\T/\Bcat\) factors through \(\Qcat\).
Once we have built \(qT\), the induced functor kills a generator,
so \(\T/\Bcat=0\) and \(\Bcat=\T\).

Here is the simplest case of the construction. Suppose the
only nonzero group is \(\testH^0(T)=U=\bigoplus_i U_i\).
Imagine that we could build objects \(C_i\) from objects of
small exponent and find maps \(qT\to C_i\) inducing the
projections \(U\to U_i\), with no other test groups on the
\(C_i\). Taken together, these maps would give an isomorphism
\(qT\simeq\bigoplus_i C_i\). In fact we can allow errors in the
projections, provided the cone of the resulting map has small
exponent. This is useful because the decomposition of \(U\)
need not lift to \(qT\).

\Needspace{12\baselineskip}
\begin{lemma}[Recovering the summands]\label{lem:recover}
Suppose \(qT\) classically generates \(\Qcat\) and the test of
\(T\) is concentrated in degree zero. Write
\[
 U=\testH^0(T)=\bigoplus_{i=1}^m U_i,\qquad
 U_{\ne i}=\bigoplus_{j\ne i}U_j .
\]
Suppose that for each \(i\) a composite of endomorphisms of \(qT\)
acts on \(U\) by a map \(A_i\) satisfying
\[
 t^c\ker A_i=0,\qquad t^c U_{\ne i}\subseteq\im A_i\subseteq U_{\ne i}.
\]
If each factor has cone of exponent at most \(c\), then \(\T\)
has a strong generator of exponent at most~\(c\).
\end{lemma}

\begin{proof}
Let \(C_i\) be the cone of the \(i\)-th composite. By the
octahedral axiom it can be built from the cones of the factors.
The long exact sequence gives
\[
 \testH^{-1}(C_i)=\ker A_i,\qquad
 \testH^0(C_i)=U_i\oplus(U_{\ne i}/\im A_i),
\]
with all other groups zero. The map \(qT\to C_i\) induces in
degree zero the quotient by \(\im A_i\). Its first component
is just the projection we wanted.

Take these maps together and complete them to a triangle
\[
               qT\longrightarrow\bigoplus_i C_i
                    \longrightarrow C\longrightarrow qT[1].
\]
Put \(K_0=\bigoplus_i\ker A_i\) and
\(R=\bigoplus_i(U_{\ne i}/\im A_i)\). In degree zero the first
arrow is the graph of a map \(\psi:U\to R\). The long exact
sequence therefore reduces to
\[
 0\longrightarrow K_0\longrightarrow\testH^{-1}(C)
 \longrightarrow U\xrightarrow{(1,\psi)}U\oplus R
 \longrightarrow\testH^0(C)\longrightarrow0 .
\]
The graph map is injective and its cokernel is \(R\), via
\((u,r)\mapsto r-\psi(u)\). Hence
\[
          \testH^{-1}(C)\simeq K_0,\qquad \testH^0(C)\simeq R,
          \qquad \testH^j(C)=0\quad(j\notin\{-1,0\}).
\]
By hypothesis \(t^c\) kills every \(\ker A_i\), hence \(K_0\).
It also kills \(R\), since \(t^cU_{\ne i}\subseteq\im A_i\).
The two groups occur in different degrees, so there is no
extension to estimate. Thus \(C\) has exponent at most \(c\), while
each \(C_i\) is built from cones of exponent at most \(c\).
The triangle recovers \(qT\) from these objects.
\end{proof}

\subsection{Two nilpotent operators}\label{sec:two}

One might try to take for \(A_i\) the projection which kills
\(U_i\) and fixes the other summands. Its image is exactly right,
but its kernel is \(U_i\) itself, which may have large exponent.
The way around this difficulty is to kill the smallest summand
first and then move the zero to the desired position.

For positive integers \(m,h\) put
\[
 M_i=k[t]/(t^{ih})\quad (1\le i\le m),\qquad
 M=\bigoplus_{i=1}^m M_i .
\]
Let \(R_1\) set the first entry to zero. For \(2\le i\le m\)
let \(R_i\) exchange entries \(i-1\) and \(i\), leaving the
others unchanged. Since the two lengths differ by \(h\), we use
reduction in one direction and multiplication by \(t^h\) in
the other,
\[
 M_{i-1}\oplus M_i\longrightarrow M_{i-1}\oplus M_i,\qquad
               (u,v)\longmapsto (\bar v,t^h u).
\]
Thus \(t^h\) kills both the kernel and the cokernel of each \(R_i\).

\Needspace{10\baselineskip}
For instance, with three summands the successive images are
\[
 (u_1,u_2,u_3)\longmapsto(0,u_2,u_3)
 \longmapsto(\bar u_2,0,u_3)
 \longmapsto(\bar u_2,\bar u_3,0).
\]
The entry multiplied by \(t^h\) is always zero. In general
\begin{equation}\label{eq:empty}
 R_i\cdots R_1(u_1,\ldots,u_m)
       =(\bar u_2,\ldots,\bar u_i,0,u_{i+1},\ldots,u_m).
\end{equation}
The image is the full complement of \(M_i\). More importantly,
the kernel is still killed by \(t^h\), however many exchanges
we have made, since each surviving entry undergoes at most one
reduction.

If the \(R_i\) were induced by endomorphisms of
\(qT\) with \(\testH^0(T)=M\) as in Lemma~\ref{lem:recover},
we would have a generator of exponent at most \(h\) while
\(T\) has exponent \(mh\).

The number of exchanges grows with \(m\), yet on a curve \(C\)
of genus two we have just two independent classes in \(H^1(\OO_C)\).
The following lemma allows us to perform all the exchanges
with two operators.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:encode}
For any \(m\) endomorphisms \(R_i\) of a \(k[t]\)-module \(M\)
killed by a power of \(t\), put \(r=m+2\), \(V=M^{\oplus r}\).
There are \(k[t]\)-linear operators \(x,y\) on \(V\) such that
all sufficiently long words in them vanish and each
\((t^2R_i)^{\oplus r}\) is a sum of words in \(x,y\).
\end{lemma}

\begin{proof}
Think of the middle \(m\) copies of \(M\) as indexed by the
maps \(R_i\). The first and last copies will allow us to select
one of them. Write \(e_j u\) for \(u\) in copy \(j\), let \(x\)
shift one place to the left, killing the first copy, and set
\[
 y e_1u=e_r(tu),\qquad
 y e_{i+1}u=e_1 R_i u\quad(1\le i\le m),\qquad y e_ru=0.
\]
Only the first of these rules moves to the right, and it introduces
a factor of \(t\). Modulo \(t\) both operators therefore strictly
lower the index. Any \(r\) letters send \(V\) into \(tV\), so
all sufficiently long words vanish.

To select \(R_i\), follow the first copy through
\(w_i=y^2x^{r-i-1}y\),
\[
 e_1u\xrightarrow{y} e_r(tu)
   \xrightarrow{x^{r-i-1}} e_{i+1}(tu)
   \xrightarrow{y} e_1(tR_i u)
   \xrightarrow{y} e_r(t^2R_i u).
\]
All other copies are killed by the first two steps, since
\(r-i-1\ge1\). To act on copy \(j\) alone, move it to the first
position before applying \(w_i\) and bring the result back from
the last position. Summing over \(j\) gives
\[
            \sum_{j=1}^r x^{r-j} w_i x^{j-1}=(t^2R_i)^{\oplus r}.
            \qedhere
\]
\end{proof}

\Needspace{18\baselineskip}
Each exchange now brings a factor of \(t^2\). We compensate by
increasing \(h\). Once \(\nu\) and the ground field are fixed,
we can choose the two operators before we know the scheme,
the test or even how many copies of the representation will occur.

\Needspace{15\baselineskip}
\begin{proposition}[Two operators suffice]\label{prop:criterion}
Fix a field \(k\) and an integer \(\nu\ge1\). There exist a nonzero
finite-dimensional \(k[t]\)-module \(V\) killed by a power of \(t\)
and two \(k[t]\)-linear endomorphisms \(x,y\) of \(V\) such that
all sufficiently long words in \(x,y\) vanish and the following
assertion holds.

Let \(\T\) be any category as in \sect{sec:towers} with a strong
generator, \(\testH^*\) any test on \(\T\) and
\(q:\T\to\Qcat=\T/\ker\testH^*\) the quotient. Suppose \(T\in\T\)
satisfies the following conditions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \(qT\) classically generates \(\Qcat\).
\item The test of \(T\) is concentrated in degree zero, with an
isomorphism of \(k[t]\)-modules
\[
            \testH^0(T)\simeq W\otimes_k V,\qquad 0<\dim_k W<\infty.
\]
\item Under this isomorphism two endomorphisms of \(qT\) induce
\(1\otimes x\) and \(1\otimes y\).
\end{enumerate}
Then \(\T\) has a strong generator \(G\) with
\[
             0<\nu\,e_{\testH}(G)\le e_{\testH}(T).
\]
In particular \(\ell_G(E)\ge \nu-1\) whenever
\(e_{\testH}(E)\ge e_{\testH}(T)\).
\end{proposition}

\begin{proof}
Take \(M=\bigoplus_{i=1}^m k[t]/(t^{ih})\) with the maps
\(R_1,\ldots,R_m\) above. Apply Lemma~\ref{lem:encode} to obtain
\(x,y\) on \(V=M^{\oplus(m+2)}\). We shall choose \(m,h\) at
the end of the proof.

Substitute the two endomorphisms of \(qT\) for \(x,y\) in the
sums of words of Lemma~\ref{lem:encode}. This gives endomorphisms
\(b_i\) of \(qT\). On each copy of \(M\) in \(W\otimes_k V\)
the map induced by \(b_i\) is \(t^2R_i\). Hence \(b_i\cdots b_1\)
acts there by \(t^{2i}R_i\cdots R_1\).

Multiplying a \(k[t]\)-linear map \(f\) by \(t^j\) increases the
exponents of its kernel and cokernel by at most \(j\). Indeed,
\(t^jf(u)=0\) implies \(t^ju\in\ker f\), and
\(\im(t^jf)=t^j\im f\).

Since \(t^h\) kills the kernel and cokernel of \(R_i\),
the cone of \(b_i\) has exponent at most \(h+2\). To apply
Lemma~\ref{lem:recover} to the composites, group together all
summands of the same length,
\[
 U=\testH^0(T)=\bigoplus_{i=1}^m U_i,\qquad
 U_i=W\otimes_k M_i^{\oplus(m+2)}.
\]
By \eqref{eq:empty} the image of the \(i\)-th composite on \(U\)
is \(t^{2i}U_{\ne i}\) and its kernel is killed by \(t^{h+2i}\).
Thus \(c=h+2m\) works for all \(i\).

Taking \(h=2m\) makes \(c=2h\), whereas \(e_{\testH}(T)=mh\).
We therefore take \(m=2\nu\). Explicitly,
\[
 V=\left(\bigoplus_{i=1}^{2\nu}k[t]/(t^{4\nu i})\right)^{\oplus(2\nu+2)},
 \qquad e_{\testH}(G)\le8\nu,\qquad e_{\testH}(T)=8\nu^2,
\]
where \(G\) is the strong generator given by Lemma~\ref{lem:recover}
with \(c=h+2m=8\nu\).
Its exponent is positive since it generates \(T\). The level
bound follows from Lemma~\ref{lem:exponent}.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Reduction to closed points}\label{sec:reduce}

Tensoring by a line bundle permutes the strong generators.
Consequently a uniform bound on the levels of \(E\) would hold,
with the very same constant, for all its line bundle twists.
A Koszul complex allows us to pass from these twists to a point.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:detect}
Let \(X\) be a connected regular scheme of finite type over a field,
\(0\ne E\in\D(X)\) and \(z\in\Supp E\) a closed point. If the
levels of \(k(z)\) are unbounded as the strong generator varies,
so are those of \(E\).
\end{lemma}

\begin{proof}
Since \(X\) is integral of finite type over a field and \(z\)
is closed, \(\dim\OO_{X,z}=\dim X=n\). Represent a regular system
of parameters at \(z\) by functions on a neighbourhood. Take the closures of
their zero divisors with multiplicities. These are Cartier by
regularity, so the corresponding sections of line bundles on
\(X\) have a Koszul complex \(K\) of \(n+1\) terms.

Near \(z\) this complex resolves \(k(z)\). Elsewhere the
sections may have further common zeros, but \(z\) is isolated
in \(\Supp K\). Hence \(k(z)\) splits off \(K\). Indeed, each
cohomology sheaf splits according to the two disjoint closed
supports, and the splitting passes to \(K\) by truncation since
all graded Hom groups between the supports vanish.

Now \(E\tens K\) contains \(E\tens k(z)\) as a summand. This is
a sum of shifts of \(k(z)\), nonzero by derived Nakayama. If
\(\mathcal L\) is the set of line bundles occurring in the
terms of \(K\), concatenation therefore gives
\[
   \ell_G(k(z))+1\le(n+1)\max_{N\in\mathcal L}
                                      \bigl(\ell_G(E\otimes N)+1\bigr).
\]
Since
\(\ell_G(E\otimes N)=\ell_{G\otimes N^{-1}}(E)\), the right
side is bounded whenever the levels of \(E\) are.
\end{proof}

\Needspace{12\baselineskip}
\section{Regular proper schemes of dimension at least two}\label{sec:proper}

Let \(X\) be a connected regular proper scheme of dimension \(n\ge2\)
over \(k\).

\begin{theorem}\label{thm:high}
For every \(0\ne E\in\D(X)\) and every \(\nu\ge1\) there is a strong
generator \(G\) such that \(\ell_G(E)\ge \nu-1\).
In particular \(\OSpec(X)=\Zge{\Rdim(X)}\).
\end{theorem}

Fix a closed point \(z\in\Supp E\). By Lemma~\ref{lem:detect}
it suffices to make the level of \(k(z)\) arbitrarily large.
Take \(V,x,y\) from Proposition~\ref{prop:criterion} for a
given \(\nu\). At a second point \(p\) we shall encode \(x,y\)
in the three quadratic terms in two local parameters \(u,v\).
The rule is
\[
             u^2\otimes\xi+uv\otimes\eta+v^2\otimes\zeta
              \longmapsto \xi+x\eta+y\zeta .
\]
Modulo terms of degree three, both parameters kill all three
quadratic monomials. We can therefore prescribe \(x\) and \(y\)
independently, even when they do not commute.

\subsection{Two evaluations on a projective model}\label{sec:prescribe}

To see what the geometry must supply, read the displayed map
one summand at a time. Its three restrictions are \(1,x,y\).
If we can realize them by maps to the same object, the first
will identify the copy of \(V\) on which we can read off the
other two. The lower order terms will give extra summands,
which we can project away.

We shall turn local coefficients into global maps by evaluating
sections twice. At \(p\) we prescribe a section up to order two.
At finitely many points away from \(p\) we recover the section
from its values. The first evaluation must be surjective, the
second an isomorphism.

In the smooth complex projective case we simply take \(Y=X\)
and \(f=\id_X\). In general we choose a geometrically integral,
geometrically normal projective scheme \(Y\) over a finite extension
\(K/k\) and a proper dominant generically finite \(k\)-morphism
\(f:Y\to X\). To see that this is possible, take a component of
\(X_{\overline k}\) dominating \(X\), with its reduced structure.
Chow's lemma \cite[Tag 02O2]{Stacks} followed by normalization
gives a normal integral projective variety birational to this
component. The variety and the map descend to a finite extension
\(K\). The resulting morphism to \(X\) is proper and dominant,
and is generically finite since both schemes have dimension \(n\).

By properness and generic flatness, \(f\) is finite flat over
some nonempty open of \(X\). Choose a closed point \(p\ne z\)
there. Here we first use \(n\ge2\). We can take two members
\(u,v\) of a regular system of parameters \(u,v,u_3,\ldots,u_n\)
at \(p\) and put
\[
   \Lambda=\OO_{X,p}/(u_3,\ldots,u_n,(u,v)^3),\qquad
   P=\Spec\Lambda,\qquad P'=f^{-1}(P).
\]
We may still enlarge \(K\) by a finite extension. Composing
the projection from the new model with \(f\) preserves finite
flatness at \(p\) and leaves \(P\) unchanged.

Take a very ample line bundle \(L\) on \(Y\) sufficiently positive that
\(\mathcal F=\bigoplus_{j=1}^{n+1}L^j\) has no higher cohomology
and the first evaluation is surjective,
\[
 \epsilon:U=H^0(Y,\mathcal F)\twoheadrightarrow
                      F_P=H^0(P',\mathcal F|_{P'}).
\]
The consecutive powers in \(\mathcal F\) ensure that it generates
\(\Perf(Y)\) by \cite[Theorem~4]{Orlov}. By finite flatness \(F_P\)
is a nonzero free \(\Lambda\)-module, and the actions of \(\Lambda\)
and \(K\) on \(F_P\) commute.

For the second evaluation we want coordinates on \(U\) indexed
by a set \(R\) of points off \(P'\). We also want a single
sheaf \(J\) with \(H^0(J)=K\) such that, by varying the map
\(J\to\OO_R\), we can send \(1\) to any vector in these
coordinates.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:prescribe}
After a finite extension of \(K\) we can choose an integral divisor
\(Z\) disjoint from \(P'\), a sheaf \(J\) on \(Z\), a finite
nonempty set \(R\subset Z\) of rational points and maps
\[
 \rho:\mathcal F\longrightarrow\OO_R,\qquad
 \tau_r:J\longrightarrow k(r)\quad(r\in R)
\]
inducing isomorphisms on derived sections.
\end{lemma}

\begin{proof}
Work first over the algebraic closure. Choose a general
member \(Z\in|L^{n+2}|\). The exponent \(n+2\) makes every
summand of \(\mathcal F(-Z)\) a negative power of \(L\), so
restriction to \(Z\) is injective on global sections of
\(\mathcal F\).

Here we use \(n\ge2\) a second time. The divisor \(Z\) has
positive dimension and is irreducible by Bertini
\cite{Jouanolou} (see also \cite[Tags 0G4C and 0FD6]{Stacks}).
It avoids the finite scheme \(P'\) and is generically reduced
by Bertini on the smooth locus of \(Y\). Since \(Y\) is normal,
condition \(S_2\) excludes embedded points of \(Z\), so \(Z\)
is integral.

Evaluations on any dense open of \(Z\) span the dual of the
space of sections of a line bundle on \(Z\), once bases of the
fibres have been fixed. Otherwise some nonzero section would
vanish on a dense open. We use this observation twice.

First choose a sufficiently ample line bundle on \(Z\) with no
higher cohomology. Choose a basis of evaluations and require
vanishing at all but one of the corresponding points. The
resulting subsheaf \(J\) has one independent section and no
higher cohomology by the long exact sequence. Its section
trivializes it on a dense open \(Z^\circ\).

By injectivity of restriction, the sections of each \(L^j\)
are determined by their values on \(Z^\circ\). For each \(j\) choose
points there whose evaluations form a basis of \(H^0(Y,L^j)^\vee\).
Since \(Z\) has positive dimension, removing the points already
used at each stage still leaves a dense open. Let \(R\) be the
union of these disjoint sets. Evaluating at each point the
summand for which it was chosen gives \(\rho\), and evaluating
\(J\) there gives \(\tau_r\). The data descend to a finite
extension, where the asserted isomorphisms follow by base change.
\end{proof}

\subsection{Realizing local values by global maps}\label{sec:original}

We now impose the condition at \(p\). Let \(N\) be the quotient
of \(\Lambda\otimes_k V\) by the \(\Lambda\)-linear relations
\begin{equation}\label{eq:quadratics}
       uv\otimes\xi=u^2\otimes x\xi,\qquad
       v^2\otimes\xi=u^2\otimes y\xi\qquad(\xi\in V).
\end{equation}
We record the effect on the filtration by powers of
\(\mathfrak m=(u,v)\). Regularity gives
\[
 \operatorname{gr}_{\mathfrak m}\Lambda
      \simeq k(p)[\bar u,\bar v]/(\bar u,\bar v)^3.
\]
Put \(V_p=k(p)\otimes_k V\). Before imposing the relations
the three graded pieces are \(V_p,V_p^{\oplus2},V_p^{\oplus3}\).
The relations lie in the last piece, which is killed by
\(\mathfrak m\). There they generate the kernel of
\[
 V_p^{\oplus3}\longrightarrow V_p,\qquad
         (\xi,\eta,\zeta)\longmapsto \xi+x\eta+y\zeta ,
\]
where \(x,y\) act on the \(V\)-factor. Thus the graded pieces of
\(N\) are \(V_p,V_p^{\oplus2},V_p\), represented by \(1\), by
\(u,v\), and by \(u^2\), respectively.

Since \(x,y\) commute with \(t\), the action of \(t\) descends
to \(N\). Regard \(N\) as a sheaf on \(P\subset X\) and put
\[
 \mathcal I=\ker(\OO_X\otimes_k V\twoheadrightarrow N),
 \qquad \testH^*(F)=H^*(X,F\tens\mathcal I).
\]
For objects supported away from \(p\) the test is ordinary
cohomology tensored with \(V\). To see what the condition at
\(p\) does, take \(J,R,\rho,\tau_r\) from Lemma~\ref{lem:prescribe},
put \(T=\Rf_*J\) and form the triangle
\[
 A=\Rf_*\mathcal F\xrightarrow{\Rf_*\rho}
 B=\Rf_*\OO_R\xrightarrow{\delta} C\longrightarrow A[1].
\]
The first arrow is an isomorphism on derived global sections.
Tensoring with \(\mathcal I\) imposes a condition at \(p\) on
sections of \(A\), whereas \(B\) is supported away from \(p\).
The cone \(C\) recovers the values excluded by this condition.

For \(\xi\in V\) let \(\bar\xi\) be the image of \(1\otimes\xi\)
in \(N\). The evaluation at \(p\) induces a surjection
\[
 \epsilon_N:U\otimes_k V\longrightarrow F_P\otimes_\Lambda N,\qquad
 \sigma\otimes\xi\longmapsto\epsilon(\sigma)\otimes\bar\xi,
\]
since \(\epsilon\) is onto and the \(\bar\xi\) generate \(N\)
over \(\Lambda\).

\Needspace{16\baselineskip}
\begin{lemma}\label{lem:rows}
The following objects have tests concentrated in degree zero,
with the indicated values.
\begin{center}
\normalfont
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Object & Description & Test in degree zero\\
\midrule
\(T\) & \(\Rf_*J\) & \(K\otimes_k V\)\\
\(B\) & \(\Rf_*\OO_R\) & \(U\otimes_k V\)\\
\(A\) & \(\Rf_*\mathcal F\) & \(\ker\epsilon_N\)\\
\(C\) & Cone of \(A\to B\) & \(F_P\otimes_\Lambda N\)\\
\(k(z)\) & Skyscraper at \(z\ne p\) & \(k(z)\otimes_k V\)\\
\bottomrule
\end{tabular}
\end{center}
For each \(w\in F_P\) there is a map \(b_w:T\to C\) inducing
\[
   K\otimes_k V\longrightarrow F_P\otimes_\Lambda N,\qquad
   \lambda\otimes\xi\longmapsto\lambda w\otimes\bar\xi .
\]
Moreover \(T,C\) and \(\ker\testH^*\) together classically
generate \(\D(X)\).
\end{lemma}

\begin{proof}
The supports of \(T,B\) and \(k(z)\) miss \(p\), so their
entries follow by taking ordinary cohomology. Here we use
\(\rho\) to identify \(H^0(X,B)\) with \(U\). Near \(p\),
finite flatness identifies \(A\) with a locally free sheaf
whose restriction to \(P\) has module of sections \(F_P\).
Tensoring the defining sequence of \(\mathcal I\) with \(A\)
and taking derived sections therefore gives a triangle
\[
 \RGamma(X,A\tens\mathcal I)\longrightarrow U\otimes_k V
   \xrightarrow{\epsilon_N} F_P\otimes_\Lambda N
   \longrightarrow \RGamma(X,A\tens\mathcal I)[1].
\]
The two middle terms are in degree zero and \(\epsilon_N\) is
surjective. This gives the entry for \(A\). Under our identification
the map on tests induced by \(A\to B\) is the inclusion of
\(\ker\epsilon_N\) in \(U\otimes_k V\). The entry for \(C\)
follows, with \(\delta\) inducing \(\epsilon_N\).

Given \(w\in F_P\), choose \(\sigma\in U\) with \(\epsilon(\sigma)=w\).
Write \((\sigma_r)_{r\in R}\) for its coordinates under \(\rho\),
and normalize the maps \(\tau_r\) so that each sends the same
generator of \(H^0(J)\) to \(1\). Then
\[
 b_w:T\xrightarrow{(\Rf_*(\sigma_r\tau_r))_{r\in R}}B
              \xrightarrow{\delta}C
\]
has the required action. The first arrow sends \(1\) to \(\sigma\)
on sections and the second applies \(\epsilon_N\) on the test.

For generation, each \(\Rf_*\tau_r\) induces an isomorphism on
the test. Thus \(\thick(T,\ker\testH^*)\) contains each
\(\Rf_*k(r)\), hence \(B\). Adjoining \(C\) gives \(A\), and
therefore all of \(\Rf_*\Perf(Y)\) since \(\mathcal F\)
generates \(\Perf(Y)\). When \(f=\id_X\) this finishes the proof.

In general the thick closure of \(\Rf_*\Perf(Y)\) in \(\Perf(X)\)
is a tensor ideal. Indeed, for \(F\in\Perf(X)\) and \(P_0\in\Perf(Y)\)
the projection formula gives
\[
           F\tens\Rf_*P_0\simeq\Rf_*(\Lf^*F\tens P_0).
\]
It contains \(\Rf_*\OO_Y\), which has full support by dominance.
It is therefore all of \(\Perf(X)=\D(X)\) by
\cite[Theorem~3.15]{Thomason}.
\end{proof}

\subsection{Recovering the two operators}\label{sec:coordinates}

We now use the four coordinates of \(N\) to identify the test
of \(C\) with a sum of copies of the test of \(T\). The field
\(K\) of the projective model may differ from the residue
field \(k(p)\). The filtration above lets us keep the two
scalar actions separate.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:coordinates}
Lift a \(K\)-basis of \(F_P/\mathfrak m F_P\) to
\(w_1,\ldots,w_s\in F_P\). The maps \(b_{\mu w_j}\) for
\(\mu=1,u,v,u^2\) and \(1\le j\le s\) give a map
\(D:T^{\oplus 4s}\to C\) which is an isomorphism on the test.
\end{lemma}

\begin{proof}
Put \(\overline F_P=F_P/\mathfrak m F_P\). Since \(F_P\) is
free over \(\Lambda\), the graded pieces of \(F_P\otimes_\Lambda N\)
are \(\overline F_P\otimes_{k(p)}\operatorname{gr}^i_{\mathfrak m}N\).
In degrees \(0,1,2\) we therefore get one, two and one copies of
\[
       \overline F_P\otimes_{k(p)} V_p
                  \simeq\overline F_P\otimes_k V .
\]
Filter the source of \(\testH^0(D)\) by putting the copies
indexed by \(\mu\) in filtration degree \(\deg\mu\).
By Lemma~\ref{lem:rows} the map respects these filtrations.
On the graded summand corresponding to \(\mu\) it is
\[
 (K\otimes_k V)^{\oplus s}\longrightarrow\overline F_P\otimes_k V,
 \qquad (\lambda_j\otimes\xi_j)_j\longmapsto
              \sum_j\lambda_j\bar w_j\otimes\xi_j .
\]
This is an isomorphism by the choice of the \(\bar w_j\).
It follows that \(\testH^0(D)\) is an isomorphism. No choice
of a coefficient field in \(\Lambda\) is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high}]
Write \(q\) for the quotient by \(\ker\testH^*\).
By Lemma~\ref{lem:coordinates}, \(qD\) identifies \(qC\) with
\((qT)^{\oplus4s}\). Lemma~\ref{lem:rows} now shows that \(qT\)
alone generates the quotient.

Let \(\pi\) project onto the copy indexed by \(u^2w_1\).
Then \(\pi(qD)^{-1}q(b_{u^2w_1})\) is the identity of \(qT\).
Keeping this projection fixed and changing the monomial gives
the two endomorphisms
\[
           \pi(qD)^{-1}q(b_{uvw_1}),\qquad
           \pi(qD)^{-1}q(b_{v^2w_1})
\]
of \(qT\). Indeed, in \(F_P\otimes_\Lambda N\) the relations
\eqref{eq:quadratics} give
\[
 uvw_1\otimes\bar\xi=u^2w_1\otimes\overline{x\xi},\qquad
 v^2w_1\otimes\bar\xi=u^2w_1\otimes\overline{y\xi}.
\]
Thus the two maps induce \(1\otimes x\) and \(1\otimes y\)
on \(K\otimes_k V\), and Proposition~\ref{prop:criterion}
applies with \(W=K\).
By Lemma~\ref{lem:rows} the tests of \(T\) and \(k(z)\) have
the same exponent, since both are nonzero direct sums of
copies of \(V\). We obtain \(\ell_G(k(z))\ge \nu-1\) for some
strong generator \(G\). Letting \(\nu\) grow gives unbounded
levels for \(E\) by Lemma~\ref{lem:detect}. The assertion about
the spectrum follows from Corollary~\ref{cor:ray} and
Remark~\ref{rem:geometric}.
\end{proof}

\Needspace{12\baselineskip}
\section{Regular proper curves of genus at least two}\label{sec:higher-genus}

Let \(C\) be a connected regular proper curve over its field of
constants \(k\), and write \(g=\dim_k H^1(\OO_C)\). At a closed
point of \(C\) we have only one local parameter. To find two
independent directions we look instead at deformations of a
line bundle. The first-order deformations of the
trivial line bundle form the space \(H^1(\OO_C)\)
\cite[Theorem~5.11]{Kleiman}.

\begin{theorem}\label{thm:curve}
Suppose \(g\ge2\). For every \(0\ne E\in\D(C)\) and every \(\nu\ge1\)
there is a strong generator \(G\) with \(\ell_G(E)\ge \nu-1\).
Consequently \(\OSpec(C)=\Zge1\).
\end{theorem}

Choose a closed point \(z\in\Supp E\) with residue field
\(\kappa=k(z)\), and let \(T\) be its skyscraper sheaf.
By Lemma~\ref{lem:detect} it suffices to make the level of
\(T\) arbitrarily large. This time \(T\) itself will generate
the quotient.

In \sect{sec:proper} we obtained endomorphisms by mapping into
a common target and inverting one of the maps. Here we reverse
the arrows. Although \(\End(T)=\kappa\), we can obtain more
endomorphisms in the quotient. For \(c\) in an algebra \(A\)
to be chosen below, a diagram
\[
                     T\xleftarrow{f_1}B\xrightarrow{f_c}T
\]
gives an endomorphism of \(qT\) whenever \(f_1\) induces an
isomorphism on the test.
To compute its action on a class, lift the class along \(f_1\)
and apply \(f_c\). This simple prescription will determine the
bundle \(B\). We first arrange that \(f_1\) is an isomorphism
on global sections and then modify \(B\) to kill \(H^1\).

\subsection{A bundle and its global sections}\label{sec:diagrams}

For a given \(\nu\), take \(V,x,y\) from Proposition~\ref{prop:criterion}. Put
\[
             M=V^\vee,\qquad a=x^\vee,\qquad b=y^\vee ,
\]
and let \(A\subseteq\End_k(M)\) be the unital algebra generated
by \(a,b\). The nonempty words in \(a,b\) span a nilpotent
ideal \(I\) with \(A/I=k\).

We shall need two bundles, both obtained by the same gluing
construction. Choose another closed point \(z'\ne z\) and
cover \(C\) by the two affine opens
\[
          C_1=C\setminus\{z'\},\qquad C_2=C\setminus\{z\}.
\]
Choose functions \(\alpha,\beta\) on \(C_1\cap C_2\) representing
two independent \v Cech classes in \(H^1(\OO_C)\). This is the
only step that requires \(g\ge2\). To any
finite-dimensional left \(A\)-module \(L\) associate the bundle
\(\mathcal U(L)\) obtained by gluing two trivial bundles with
fibre \(L\) by the transition
\[
                         1+\alpha a+\beta b .
\]
This is invertible by nilpotence of \(I\). Maps of modules give
maps of bundles, and the construction is exact, as one sees on
each open. The filtration by \(I^jL\) exhibits \(\mathcal U(L)\)
as an iterated extension of copies of \(\OO_C\). The pair of
operators on \(L\) is a nilpotent representation of the quiver
with one vertex and two loops. For the role of such representations
in the study of thick subcategories on smooth projective curves,
see Elagin and Lunts \cite{EL}.

We claim that every global section is constant in both charts
and is killed by both operators. More precisely,
\begin{equation}\label{eq:sections}
         H^0(C,\mathcal U(L))=S,\qquad S=\ker a\cap\ker b
                 \ \subseteq L .
\end{equation}
Certainly the transition fixes \(S\). Conversely, if \(L\ne0\)
then \(S\ne0\), since it contains the last nonzero \(I^jL\).
By induction on \(\dim L\), every section maps in \(\mathcal U(L/S)\)
to a constant \(\bar v\) killed by \(a,b\).
Choose a lift \(v\in L\), so \(av,bv\in S\). The two constant
local lifts differ under the transition by
\(\alpha av+\beta bv\). Since \(\bar v\) lifts to a global
section, this difference is a coboundary. Thus
\[
                [\alpha]\otimes av+[\beta]\otimes bv=0
                         \quad\text{in }H^1(\OO_C)\otimes_k S .
\]
Independence gives \(av=bv=0\), hence \(\bar v=0\). Our section
therefore belongs to the trivial subbundle with fibre \(S\),
as claimed.

Take \(\mathcal P=\mathcal U(M)\). Since \(t\) commutes with
\(x,y\) on \(V\), its transpose on \(M\) is \(A\)-linear and
acts on \(\mathcal P\). Precomposition gives the \(k[t]\)-action
on the test \(\testH^*=\Hom^*(\mathcal P,-)\). Write \(q\)
for the quotient by the kernel of the test.

The test of \(T\) is concentrated in degree zero. Using the
trivialization on \(C_1\) at \(z\), we obtain
\begin{equation}\label{eq:testspace}
        \testH^0(T)=\Hom_k(M,\kappa)\simeq\kappa\otimes_k V .
\end{equation}
Here is the reason for taking duals. Under \eqref{eq:testspace}
the operators \(1\otimes x\) and \(1\otimes y\) correspond to
\(u\mapsto u\circ a\) and \(u\mapsto u\circ b\), respectively.
For \(c\in A\) write \(uc=u\circ c\) on the fibre. In general
\(c\) need not commute with the transition matrix, so it need
not define an endomorphism of \(\mathcal P\). We shall obtain
all the maps \(uc\) from a single lift of \(u\).

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:record}
There are a bundle \(B\) and maps \(f_c:B\to T\) for
\(c\in A\) such that \(H^0(f_1)\) is an isomorphism and every
\(u:\mathcal P\to T\) lifts to a map \(\widetilde u:\mathcal P\to B\)
satisfying \(f_c\widetilde u=uc\) for every \(c\).
\end{lemma}

\begin{proof}
A lift of \(u\) should remember \(u(cv)\) for every \(c\in A\).
Accordingly take \(J=\Hom_k(A,\kappa)\) with left \(A\)-action
\((d\varphi)(c)=\varphi(cd)\). Then
\[
                M\longrightarrow J,\qquad
                v\longmapsto \bigl(c\mapsto u(cv)\bigr)
\]
is \(A\)-linear, even though \(u\) is only \(k\)-linear. Applying
\(\mathcal U\) gives the desired map \(\widetilde u\) to
\(B=\mathcal U(J)\). On the fibre at \(z\) take \(f_c\) to be
evaluation at \(c\), extended \(\kappa\)-linearly. By construction
\(f_c\widetilde u=uc\).

Applying \eqref{eq:sections} to \(J\) gives
\[
          H^0(C,B)=\{\varphi\in J:\varphi(Aa+Ab)=0\}
                   =\Hom_k(A/I,\kappa).
\]
Indeed, \(Aa+Ab=I\), since every nonempty word ends in \(a\)
or \(b\). As \(A/I=k\), evaluation at \(1\) identifies this space with
\(\kappa=H^0(C,T)\).
\end{proof}

\subsection{Passing from sections to derived sections}\label{sec:simul}

To invert \(f_1\) in the quotient it would suffice to have
\(H^1(B)=0\). Indeed, \(f_1\) would then induce an isomorphism
on \(\Hom^*(\OO_C,-)\), and hence on \(\Hom^*(\mathcal P,-)\)
because \(\mathcal P\) is an iterated extension of copies of
\(\OO_C\). To arrange this vanishing we shall use several
copies of the diagram, as the coefficient space \(W\) in
Proposition~\ref{prop:criterion} permits.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:modify}
For every bundle \(B\) there is an inclusion
\(j:B^{\oplus p}\hookrightarrow B'\) with locally free cokernel,
\(p\ge1\), such that \(H^0(j)\) is an isomorphism and \(H^1(B')=0\).
\end{lemma}

\begin{proof}
Put \(d_B=h^1(B)\). If \(d_B=0\), take \(p=1\) and \(j=\id_B\).
Otherwise choose a line bundle \(N\) of sufficiently large degree
that \(H^1(N)=0\) and \(p=h^0(N)>0\). In an extension
\[
        0\longrightarrow B^{\oplus p}\xrightarrow{j}B'
             \longrightarrow N^{\oplus d_B}\longrightarrow0
\]
both requirements on \(B'\) hold precisely when the boundary
\[
       \partial:H^0(N^{\oplus d_B})\longrightarrow H^1(B^{\oplus p})
\]
is invertible. We have chosen the multiplicities so that both
spaces have dimension \(p d_B\).

Fix a nonzero section \(s\) in the source. As the extension
varies, the boundary maps form a linear space of matrices and
\(\partial(s)\) runs through the entire target. Indeed, evaluation
at \(s\) is pullback of extensions along \(s:\OO_C\to N^{\oplus d_B}\).
This map is injective by integrality of \(C\), and pullback is
surjective because \(\Ext^2(\coker s,B^{\oplus p})=0\). On a
regular curve the sheaf \(\mathcal E\!xt^1\) has finite support
and the higher sheaf Ext groups vanish, so the assertion follows
from the local-to-global spectral sequence.

It remains to find one boundary map with trivial kernel.
Over a finite field, a uniformly chosen extension class gives
\(\partial(s)=0\) with probability \(|k|^{-p d_B}\). Summing
over \(s\ne0\), we find that the expected number of nonzero
sections in the kernel is \((|k|^{p d_B}-1)|k|^{-p d_B}<1\).
Some boundary is therefore injective.

Over an infinite field, choose a boundary \(F\) of maximal rank
\(r\). If \(r<p d_B\), write \(F=\diag(I_r,0)\) in suitable bases.
Prescribing the image of the last basis vector gives a boundary
\(F'\) with nonzero bottom right entry. In \(F+\lambda F'\),
the minor obtained by bordering \(I_r\) with the last row and
column has that entry as its linear coefficient. It is therefore
nonzero for some \(\lambda\in k\), contrary to maximality.
\end{proof}

\subsection{Endomorphisms in the quotient}\label{sec:lifting}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Apply Lemma~\ref{lem:modify} to the bundle \(B\) of
Lemma~\ref{lem:record}. Since \(\coker j\) is locally free and
\(T\) has finite support, \(\Ext^1(\coker j,T)=0\). We may thus
extend each \(f_c^{\oplus p}\) across \(j\) to a map
\(f'_c:B'\to T^{\oplus p}\). The map \(f'_1\) is an isomorphism
on derived sections and hence on the test.

The lift in Lemma~\ref{lem:record} now computes the inverse
we need. Given \(u:\mathcal P\to T\) in one copy, place
\(\widetilde u\) in the corresponding copy of \(B\) and compose
with \(j\). Then
\[
          f'_1j\widetilde u=u,\qquad f'_cj\widetilde u=uc .
\]
Thus \(q(f'_c)q(f'_1)^{-1}\) acts on each copy by \(u\mapsto uc\),
independently of the extensions chosen. By \eqref{eq:testspace},
taking \(c=a,b\) gives precisely \(1\otimes x,1\otimes y\)
on \(\kappa^{\oplus p}\otimes_k V\).

The same bundle \(B'\) proves generation. The triangle of \(f'_1\)
puts \(B'\) in \(\thick(T,\ker\testH^*)\). This subcategory
contains all twists \(B'(iz)\), since successive twists differ
by a sum of copies of \(T\). The powers of the ample line
bundle \(\OO_C(z)\) generate \(\Perf(C)\) by
\cite[Theorem~4]{Orlov} applied to a very ample power. We therefore
obtain \(B'\otimes F\) for every perfect \(F\). Their thick closure
is a tensor ideal containing a bundle of positive rank everywhere,
so it is all of \(\Perf(C)\) by \cite[Theorem~3.15]{Thomason}.

Consequently \(q(T^{\oplus p})\) classically generates the
quotient. Apply Proposition~\ref{prop:criterion} to \(T^{\oplus p}\)
with \(W=\kappa^{\oplus p}\). Since \(T\) and \(T^{\oplus p}\)
have the same exponent, we obtain \(\ell_G(T)\ge \nu-1\) for
some strong generator \(G\).

Letting \(\nu\) grow and applying Lemma~\ref{lem:detect} gives
unbounded levels for \(E\). By Corollary~\ref{cor:ray} and
Remark~\ref{rem:geometric}, the spectrum is \(\Zge{\Rdim(C)}\).
Finally \(\Rdim(C)=1\) by \cite[Corollary~1.2]{CardosoII}.
\end{proof}

\Needspace{7\baselineskip}
\begin{mainproof}{Theorem}{thm:pointed}
For the prescribed \(E\ne0\), Theorems~\ref{thm:high} and~\ref{thm:curve}
give unbounded levels. By Remark~\ref{rem:geometric} we may apply
Corollary~\ref{cor:levels} to obtain every nonnegative integer.
\end{mainproof}

\Needspace{12\baselineskip}
\section{Regular proper curves of genus zero}\label{sec:zero}

Let \(C\) be a connected regular proper curve of genus zero
and write \(k=H^0(C,\OO_C)\). For the split projective line the
following result is due to Orlov \cite[Proposition~15]{Orlov}.
Evaluation gives the same answer without a rational point.

\begin{proposition}\label{prop:zero}
One has \(\OSpec(C)=\{1,2\}\). For each nonempty effective divisor
\(D\), the object \(G_D=\oc\oplus\OO_D\) has time two.
More precisely, \(\ell_{G_D}(k(z))=2\) for any closed point
\(z\) off \(D\).
\end{proposition}

\subsection{Indecomposable sheaves in genera zero and one}
\label{sec:sheaf-facts}

We recall the facts common to the present case and genus one.
In both sections write \(g=g(C)\) and take degrees and slopes
over the exact field of constants.

It suffices to bound the level of each indecomposable sheaf.
Indeed, \(\coh C\) is hereditary. The sheaves
\(\mathcal{E}\!xt^i\) vanish for \(i>1\) and have finite support
for \(i=1\), so the local-to-global spectral sequence gives
\(\Ext^i=0\) for \(i>1\). The truncation triangles therefore
split. Each cohomology sheaf is itself the direct sum of its
torsion subsheaf and a vector bundle, since an extension of a
bundle by torsion splits. Finally, Hom finiteness and idempotent
completeness give the Krull--Schmidt property.

In particular, no generator on a curve has time zero.
For a fixed object \(G\), the subcategory \(\cl G0\) contains only
finitely many indecomposables up to shift. Yet for any closed point \(p\)
the line bundles \(\OO(jp)\) have distinct degrees as \(j\)
varies, and each is indecomposable.

Give a nonzero bundle its usual slope \(\mu=\deg/\rk\) and a
nonzero torsion sheaf slope \(\infty\). What distinguishes
genus zero and genus one is that every indecomposable bundle \(V\) is semistable.
To see this over \(k\), choose a subbundle \(A\) of maximal slope
and, among these, of maximal rank. This is the first term of the
Harder--Narasimhan filtration \cite{HN}. It exists because an
embedding of \(V\) into a sum of copies of a line bundle bounds
the slopes above, while \(\rk V\) bounds their denominators.
Every nonzero subbundle of \(V/A\) has slope less than \(\mu(A)\),
as one sees by taking its preimage in \(V\). Since
\(\deg\omega_C=2g-2\le0\) \cite[Tag 0BS6]{Stacks}, Serre duality
now gives
\[
        \Ext^1(V/A,A)^\vee=\Hom(A,(V/A)\otimes\omega_C)=0 .
\]
Thus \(A\) splits off \(V\), whence \(A=V\).

At each slope the semistable sheaves form an abelian length
category closed under extensions. For finite slope, the image
of a nonzero map between two such bundles has slope at least
that of the source, and its saturation has slope at most that
of the target. Equality forces the image to be saturated and
of the common slope. The assertion for kernels and cokernels
follows, and rank bounds the length. At slope \(\infty\) we
simply have the torsion sheaves.

\subsection{Evaluation in genus zero}

The negative degree of \(\omega_C\) makes the first evaluation
especially effective. Once we have chosen one indecomposable bundle,
there is only one possible indecomposable sheaf in its right
orthogonal, up to isomorphism.
\Needspace{7\baselineskip}
\begin{proof}[Proof of Proposition~\ref{prop:zero}]
Since \(\deg\omega_C=-2\), Serre duality makes the semistable
category of each finite slope semisimple. It has at most one
simple object up to isomorphism. Indeed, the Euler pairing of
two such simples is the product of their ranks by Riemann--Roch,
so there is a nonzero map between them.

A strong generator \(G\) contains an indecomposable bundle \(A\)
up to shift, since torsion sheaves alone cannot generate. Thus
\(\End(A)\) is a division algebra and \(\Ext^1(A,A)=0\).
Evaluating a homogeneous basis of \(\Hom^*(A,M)\) over
\(\End(A)\) gives, for any \(M\), a triangle
\[
      A_M\longrightarrow M\longrightarrow P_M\longrightarrow A_M[1],
      \qquad A_M\in\cl A0,\quad\Hom^*(A,P_M)=0.
\]
For every indecomposable sheaf \(F\) occurring up to shift in
\(P_M\) we have
\[
     0=\chi(A,F)=\rk(A)\deg(F)+\rk(F)\bigl(\rk(A)-\deg(A)\bigr).
\]
Hence \(F\) is a bundle of slope \(\mu(A)-1\), which determines
it up to isomorphism independently of \(M\).

We need only find this bundle once. Taking \(M=G\) does so,
for \(P_G\) cannot vanish. Otherwise \(G\) would belong to
\(\cl A0\), a proper thick subcategory since maps there reduce
to matrices over a division algebra and no skyscraper sheaf
belongs to it. Thus \(P_M\in\cl{P_G}0\subseteq\cl G1\) for
all \(M\). The triangle puts \(M\) in \(\cl G2\), giving the
upper bound of two.

In fact this argument applies to any \(G\) containing such an
\(A\) with \(P_G\ne0\), in particular to \(G_D\) with \(A=\oc\).
It also constructs a generator of time one. Indeed all \(M\) lie
in \(\cl{A\oplus P_G}1\), and time zero is impossible.

Let \(z\) lie off \(D\). Apply derived restriction to \(2z\) to a
tower of two layers from \(G_D\).
The two layers become sums of shifts of the free module over
\(\OO_{2z}\). Between equal shifts the boundary has scalar entries
in \(k\), since the surviving summands come from \(\oc\). The other
entries vanish by affineness. Row reduction over \(k\) shows that
the cone has free cohomology over \(\OO_{2z}\), as do its direct
summands since this ring is local. The derived restriction of \(k(z)\)
has nonfree zeroth cohomology \(k(z)\). Hence \(k(z)\notin\cl{G_D}1\).
\end{proof}

\Needspace{24\baselineskip}
\section{Regular proper curves of genus one}\label{sec:one}

Let \(C\) be a connected regular proper curve of genus one. Write
\(k=H^0(C,\oc)\), let \(k^s\) be a separable closure and let \(\kk\)
be an algebraic closure containing it. The \emph{index} \(I\) of \(C\)
is the greatest common divisor of the degrees of its closed points.
If \(C\) is smooth, put \(\epsilon=1\) when its Jacobian has a
nonidentity point of order two over \(k^s\), and \(\epsilon=0\) otherwise.
In characteristic two the distinction between \(k^s\) and \(\kk\)
is essential.

\begin{theorem}\label{thm:one}
One has \(\OSpec(C)=\{1,\ldots,\udim(C)\}\). The following table
and the test below determine \(\udim(C)\).
\begin{center}
\normalfont
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lccc@{}}
\toprule
Curve & \(I=1\) & \(I=2\) & \(I\ge3\)\\
\midrule
Smooth, \(\epsilon=1\) & 4 & 3 & 2\\
Smooth, \(\epsilon=0\) & 3 & 2 & 2\\
Geometrically integral and nonsmooth & 4 & 3 & 2\\
Geometrically nonreduced & impossible & 3 & test\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The curve remains regular and connected over \(k^s\) by separable base
change and the choice of constants. It is geometrically irreducible,
since the further purely inseparable extension preserves the topology.
A rational point would be smooth, excluding geometric nonreducedness.
The dualizing line is trivial by degree and duality. A line bundle of
positive degree \(d\) therefore has \(d\) independent sections.
In particular a divisor of degree \(I\) is equivalent to an effective
one, necessarily a single point of degree \(I\).

\subsubsection{The test for geometrically nonreduced curves of high index.}
Suppose \(q=I\ge3\). Choose a point \(P\) of degree \(q\) and a nonconstant
\(t\in V=H^0(\OO(P))\subset K=k(C)\). Write \(V_2=H^0(\OO(2P))\).
We have \(\udim(C)=2\) unless the following three conditions hold.
\begin{equation}\label{one:test}
 \operatorname{char} k=2,\qquad
 v^2=a_v t^2+b_v\quad(v\in V,\ a_v,b_v\in k),\qquad
 [L:k]=2q,
\end{equation}
where \(L=k(\sqrt{a_v},\sqrt{b_v}:v\in V)\). One basis of \(V\) suffices.
If \eqref{one:test} holds, \(K\subset L(t)\) has index two. Form the subspace
\[
 W_P=\{\lambda(1)\mid \lambda:L(t)\longrightarrow K
       \text{ is }K\text{-linear and }\lambda(L)\subset V_2\}.
\]
Then \(\udim(C)=2\) if \(1,t^2\in W_P\), and \(\udim(C)=3\) otherwise.
The test is independent of \(P,t\), as proved in \sect{one:high}.

This is a finite linear calculation once \eqref{one:test} is satisfied.
Choose \(\alpha\in L\setminus k\). Since \(k\) is algebraically closed
in \(K\) by normality and properness, \(1,\alpha\) form a \(K\)-basis
of \(L(t)\). For either prescribed value of \(\lambda(1)\), the
unknown \(\lambda(\alpha)\) lies in \(V_2\). Requiring the images of a
\(k\)-basis of \(L\) to lie in \(V_2\) gives linear equations over \(k\).

\subsubsection{Plan of the proof.}
Rank and degree give \(\udim(C)\le4\) and reduce the question of
sharpness to two kinds of pairs. Outside characteristic two,
Sections~\ref{one:setup}--\ref{one:small} suffice.
In characteristic two we use the vanishing criterion of
\sect{one:count} to settle the remaining cases in
Sections~\ref{one:smooth} and~\ref{one:high}.

\Needspace{9\baselineskip}
\subsection{Stable sheaves and evaluation}\label{one:setup}

We use the facts about indecomposables in \sect{sec:sheaf-facts}.
Write \([X]=(\rk X,\deg X)\), changing sign under a shift by one.
The Serre functor is \([1]\), and Riemann--Roch reads
\(\chi(X,Y)=\det([X],[Y])\).
For indecomposable sheaves of distinct slopes semistability and
duality concentrate graded Hom in one degree. Thus also for shifted
indecomposables,
\[
              \det([X],[Y])<0\quad\Longrightarrow\quad\Hom(X,Y)=0,
\]
since the only nonzero degree must be odd.

Over an algebraically closed field one has Atiyah's classification
of bundles on an elliptic curve \cite{Atiyah}. Over our field the
following consequence of duality suffices. At a fixed slope the
simple objects are the stable sheaves. For two of them
\(\Ext^1(H,J)=\Hom(J,H)^\vee\). In particular self-extensions
have dimension one on either side over the division ring \(\End H\).
By Gabriel's criterion
\cite{Gabriel} (see \cite[Theorem~1.7.1]{CK}), every indecomposable at this slope is
uniserial, meaning that its subobjects at that slope form a chain.
Its factors are all isomorphic to a single simple \(H\). It is
determined by \(H\) and its length, since the nonsplit extension
by one more factor is unique up to isomorphism by duality with
maps to the simple top. In particular a division endomorphism ring
implies stability.

\subsubsection{Ghosts and trace.}
Maps killing \(\gHom(G,-)\) are called
\(G\)-ghosts. They form an ideal.
A nonzero object \(X\) belongs to \(\cl Gb\) exactly when every
product of \(b+1\) ghosts out of \(X\) vanishes. Indeed the first
ghost kills the map from the first layer of a tower, so it factors
through the object built from the remaining layers. Induct on the
length and pass to summands. Conversely evaluate
a graded basis of maps from \(G\), pass to the cone and repeat. Each
arrow to the cone is a ghost. The fibre of the composite has the desired
tower by the octahedral axiom, and a zero composite splits its source
off that fibre. Thus \(\Theta(G)\le b\) precisely when all
products of \(b+1\) ghosts vanish.

If a product of \(m\) ghosts is nonzero, take a nonzero product of
indecomposable components. Postcompose the last map by Serre duality to
obtain ghosts with nonzero composite trace
\begin{equation}\label{one:cycle}
              X_0\longrightarrow X_1\longrightarrow\cdots
                 \longrightarrow X_m=X_0[1].
\end{equation}
Every cyclic rotation, with the appropriate shifts, still has nonzero
trace. Exactly one arrow is an extension, since the degrees are zero
or one and sum to one. Thus we can arrange \(m-1\) ordinary sheaf maps
followed by an extension.

\Needspace{5\baselineskip}
\subsubsection{Evaluation.}
Here every nonzero sheaf has a self-extension.
We use a variant of the twists of Seidel and Thomas \cite{ST} (see
also \cite{BK}), allowing endomorphism division rings whose centres
are inseparable over \(k\).
For a stable sheaf \(H\), put \(\Delta=\End(H)\). Define the twist \(A_H\) and
its arrow \(a_H\) by the functorial evaluation triangle in the enhancement
\begin{equation}\label{one:twist}
 FRX\longrightarrow X\xrightarrow{a_H(X)} A_H X\longrightarrow FRX[1],
 \qquad F=(-)\otimes_\Delta H,\quad R=\RHom(H,-).
\end{equation}
Here \(F\) is defined on bounded complexes of finite right
\(\Delta\)-modules. Since these modules are semisimple, \(FRX\)
is a sum of shifts of \(H\). Every \(H\)-ghost out of \(X\)
factors through \(a_H(X)\), which is itself an \(H\)-ghost. For
\(H=k(P)\) this arrow is multiplication \(X\to X(P)\) by the
divisor section, since its fibre is \(i_*i^!X\) for \(i:P\hookrightarrow C\).
For twists \(A,B\) we list evaluation arrows in \emph{chronological
order}. Thus the word \(AB\) means \(X\to AX\to B(AX)\).
We use \(\circ\) for ordinary functor composition.

\begin{lemma}\label{one:equiv}
The functor \(A_H\) is an equivalence, fixes \(H\) up to isomorphism and acts on
rank and degree by \(w\mapsto w-\det([H],w)[H]/\dim_k\Delta\).
\end{lemma}
\begin{proof}
The numerical action is Riemann--Roch. The identity splits off in
evaluation on \(H\), leaving \(A_H H\simeq H\). On graded Hom, the K\"unneth isomorphism
\[
 \gHom(H,FRX)\simeq\gHom(H,X)\otimes_\Delta\gHom(H,H)
\]
holds because \(\Delta\) is a division algebra. This requires no
splitting of the derived endomorphism bimodule. The counit is the identity
on the summand from \(\End(H)\), so projection identifies its kernel
with the summand from \(\Ext^1(H,H)\). Cancelling the shift
gives naturally
\[
 \gHom(H,A_H X)\simeq\gHom(H,X)\otimes_\Delta\Ext^1(H,H).
\]
Here \(\Ext^1(H,H)=\Delta^\vee\) has rank one on either side.
Naturality applied to \(\id_H\) shows that \(A_H\) detects nonzero maps
out of \(H\). Dimensions give bijectivity on these Hom spaces. For a
source \(Z\in H^\perp\) the same follows from \eqref{one:twist} and duality,
and \(A_H Z\simeq Z\).

Both \(F\) and \(R\) have adjoints on either side by Serre duality.
On the module side the Serre functor is tensoring by \(\Delta^\vee\),
an invertible bimodule since \(\Delta\) is a finite-dimensional division
algebra. Taking adjoints of \eqref{one:twist} in the enhancement therefore
gives a right adjoint to \(A_H\). By the preceding bijections the cone of the adjunction unit
is in \(H^\perp\) and right orthogonal to \(H^\perp\), hence zero.
The fully faithful image contains \(H\) and \(H^\perp\), so has zero
right orthogonal and is all of \(\D(C)\).
\end{proof}

\Needspace{10\baselineskip}
\subsection{Numerical bounds and the two possible pairs}\label{one:pairs}

To show \(\Theta(G)\le b\) it suffices, for every indecomposable
\(X\), to construct \(b+1\) successive arrows out of \(X\)
with zero composite and each fibre in \(\cl G0\). The fibre of
the composite lies in \(\cl Gb\) and contains \(X\) as a summand.

\Needspace{5\baselineskip}
\subsubsection{Repeated evaluation in one layer.}
For an indecomposable \(S\) of length \(i\) with stable factor \(H\), set
\(e_S=i\dim_k\End(H)\). If \(X\) is indecomposable of different slope,
the fibre of
\[
                  X\longrightarrow A_H^i X
\]
along the successive evaluation arrows is a sum of shifts of \(S\).
Indeed shift \(X\) so that maps from \(H\) occur in degree zero, and
put \(b=\dim_{\End(H)}\Hom(H,X)\). This remains true with the same \(b\)
after each twist by Lemma~\ref{one:equiv}. The fibre is therefore a sheaf
filtered by \(i\) copies of \(H^{\oplus b}\). Its socle is \(H^{\oplus b}\),
by applying \(\Hom(H,-)\) to the fibre triangle and using
\(\Hom(H,A_H^i X[-1])=0\) and the ghost property. Its \(b\) indecomposable summands have
length at most \(i\), since the filtration has semisimple layers.
Their total length is \(ib\), so each is \(S\). In particular the
numerical move available in one layer is
\(w\mapsto w-\det([S],w)[S]/e_S\), by iterating Lemma~\ref{one:equiv}.

\Needspace{9\baselineskip}
\begin{proposition}\label{one:num}
For indecomposable sheaves \(S,T\) of distinct slopes put
\(c=|\det([S],[T])|\), \(m=c/e_S,\ l=c/e_T,\ Q=ml\).
Then \(m,l\) are positive integers and
\[
 \Theta(S\oplus T)\le
 \begin{cases}2&Q\ge3,\\3&Q=2,\\4&Q=1.\end{cases}
\]
One may also use a torsion member \(\OO_D\) with \(e_{\OO_D}=\deg D\)
for any nonempty effective divisor \(D\).
\end{proposition}
\begin{proof}
Integrality follows from Riemann--Roch over the division rings of the
stable factors, since \(c/e_S=|\chi(H,T)|/\dim_k\End H\), and likewise
for \(T\). For \(\OO_D\) use \(X\to X(D)\) on bundles, with fibre
a sum of shifts of \(\OO_D\). At equal slopes take the identity.

Choose signs so \(s=[S],t=[T]\) have determinant \(c\).
In coordinates \(w=as+bt\) the one-layer moves just proved are
\(A(a,b)=(a-mb,b)\) and \(B(a,b)=(a,b+la)\).
Interchange the centres and adjust signs so \(mb^2\ge la^2\).
Using ordinary composition, with the rightmost map acting first, we get
\[
 \det\bigl(w,(A^p\circ B^j\circ A^r)(w)\bigr)/c
     =(p+r)mb^2+jl(a+pmb)(a-rmb).
\]
For \(Q\ge2\) take \(p=r=1\), and \(j=1\) for \(Q\ge3\) or \(j=2\)
for \(Q=2\). This is at most \((2-j(Q-1))mb^2\), with equality at
zero impossible. Indeed it would require \(Q\in\{2,3\}\) and
\(mb^2=la^2\), hence \(Q=(la/b)^2\). For \(Q=1\) take \(j=2\) and the better of
\((p,r)=(1,2),(2,1)\), giving \(2a^2-b^2-2|ab|<0\).
A negative determinant rules out a degree-zero map between the two
shifted indecomposables, by semistability and duality. Thus the
composite vanishes. Its fibre has at most three, four or five layers
respectively and contains the source as a summand.
\end{proof}

\Needspace{5\baselineskip}
\subsubsection{Normalization.}
A generator has two summands of different slopes up to shifts, since
complexes whose cohomology is semistable at one fixed slope form
a proper thick subcategory. The time of the pair bounds that of the generator. Its
\(Q\) is the product of the two lengths times \(Q\) for the stable
factors. Thus \(Q=1\) forces stability, as does \(Q=2\) if \(Q=1\)
is impossible. The equivalence of Lemma~\ref{one:equiv} and its inverse
permit both signs of a rank subtraction while fixing the centre.
They preserve the time of the pair.

For \(Q=1\) both endomorphism dimensions are \(c\). Twist at either
summand or use its inverse to subtract the smaller rank from the larger.
Shifts correct signs, and the transformed sheaves remain stable by
their division rings. Eventually one is a point of degree \(c\) and the
other has rank one, hence endomorphism dimension one. Thus \(c=1\),
and a line twist gives \(\oc\oplus k(o)\) for a rational point \(o\).

If \(I>1\), a time above two requires \(Q=2\). Label the stable factors
by \(e_S=c,\ e_T=c/2\). For positive ranks \(r,t\), replace \(t\) by
\(t-r\) if \(t\ge r\), and \(r\) by \(|r-2t|\) otherwise, again by
a twist or its inverse. The sum decreases. If \(S\) becomes torsion,
\(T\) is a line and \(c=2\). If \(T\) becomes a point of degree \(q=c/2\),
\(S\) has rank two. Its division ring acts on \(\Hom(S,k(R))\)
for each point \(R\) and on \(\gHom(S,\oc)\). Thus \(q\mid\deg R\)
and \(2q\mid\deg S\). Hence \(q=I\), and a line twist normalizes the
degree. The possibilities, with the time of the pair preserved, are
\begin{equation}\label{one:normal}
 G=S\oplus k(P),\quad q=\deg P=I,\qquad
 \begin{cases}
 S=\oc,\quad q=2,\\
 \rk S=2,\quad \deg S=0,\quad \dim_k\End S=2q .
 \end{cases}
\end{equation}

\Needspace{5\baselineskip}
\subsubsection{Endomorphisms in rank two.}
In the second case put \(K=k(C)\) and \(\Delta=\End S\). Every element has characteristic
polynomial in \(k[T]\), since its coefficients are global functions.
If one has distinct roots, they are conjugate by the division property.
Over \(k^s\) its eigenlines have equal degree and hence degree zero.
Their sum has endomorphism dimension at most four, with equality only
when the lines are isomorphic. Thus \(q=2\) and \(S_{k^s}\simeq M^{\oplus2}\).

Suppose instead that every characteristic polynomial has a repeated
root. If \(2\) is invertible, the root lies in \(k\), forcing every
element to be scalar. Thus the characteristic is two.
Cayley--Hamilton gives \(x^2\in k\) and every \(x\in\Delta\)
has trace zero, including products. For traceless two-by-two matrices,
\(xy+yx=\operatorname{tr}(xy)\id=0\).
Thus \(\Delta\) is a field. In \(M_2(K)\) any nonscalar element of
\(\Delta\) generates
a quadratic field, since \(k\) is algebraically closed in \(K\) by normality.
This field is its own centralizer, so \([K\Delta:K]=2\).
This alternative is impossible on a geometrically integral curve, where
\([K\Delta:K]=[\Delta:k]=2q\).

\Needspace{5\baselineskip}
\subsubsection{Time one.}
If \(\deg L\ge4\), the bundle \(L^{-1}\oplus\oc\oplus L\) has time one.
Otherwise \eqref{one:cycle} gives an ordinary ghost \(X\to Y\) followed by
an extension ghost \(Y\to X[1]\) of nonzero composite trace. For torsion
or slope \(>1\) the evaluation cone at \(\oc\) is a bundle shifted by
one, by indecomposability and negative rank. Thus the centre \(L^{-1}\)
forces \(\mu(X)\le-3\). If \(Y\) is a bundle, dualize the map to obtain
\(\mu(Y)\ge3\), since the three
centres are closed under duality and Serre duality exchanges the two
annihilation conditions.
Evaluation onto \(Y\) has semistable kernel of slope
\(-\mu(Y)/(\mu(Y)-1)\ge-3/2\) (slope \(-1\) for torsion).
Hence every \(X\to Y\) lifts through a sum of copies of \(\oc\) by duality,
contradicting the trace. Time zero is impossible by the infinitely many
degrees of line bundles.

\Needspace{10\baselineskip}
\subsection{Two evaluations and one adjunction}\label{one:pencil}

To decide when the bounds of Proposition~\ref{one:num} are sharp,
we shall compute a composite of evaluation arrows by adjunction.
Let \(S\) be a stable sheaf and \(H\) a line bundle with a section
\(s\). Put \(A=A_S,\ B=(-)\otimes H,\ U=S\otimes H\), and take
multiplication by \(s\) as the \(B\)-arrow.

\begin{lemma}\label{one:two}
Let \(F:D^b(\PP^1_l)\to\D(C)\) be \(k\)-linear exact with right adjoint \(R\),
where \(l/k\) is finite. Suppose \(F\) sends two consecutive line bundles
\(E_0,E_1\) in increasing degree to stable sheaves \(S,U\), induces their
endomorphism isomorphisms and identifies
\(\gHom(E_0,E_1)\simeq\gHom(S,U)\).
Evaluating first at \(U\), then at \(S\), gives the counit boundary
\(\partial_X:X\to JX=\Cone(FRX\to X)\), up to an isomorphism of targets.
\end{lemma}
\begin{proof}
The exceptional pair on the line gives a triangle
\(C_1\to RX\to C_0\to C_1[1]\) with \(C_i\) sums of shifts of \(E_i\).
Map its image under \(F\) to \(FC_1\to X\to A_U X\) by the counit.
The first arrow of the latter is evaluation by adjunction. Comparing
graded Hom from \(E_0\) in the original triangle with graded Hom from
\(S\) in the latter gives isomorphisms at the first two terms by
hypothesis and adjunction. Hence \(FC_0\to A_U X\) is evaluation at
\(S\). The octahedron for \(FC_1\to FRX\to X\) gives the assertion,
including the map from \(X\).
\end{proof}

Move the first \(A\) past the multiplication in \(ABA\) by naturality.
Its centre becomes \(U\). Thus
\begin{equation}\label{one:aba}
 ABA(X)=\big(X\xrightarrow{s}BX\xrightarrow{\partial_{BX}} J(BX)\big).
\end{equation}
In both applications the counit sequence commutes with tensoring by
\(H\). Placing another \(B\) at either end therefore gives the same map
\begin{equation}\label{one:baba}
 ABAB(X)=BABA(X)=
 \big(X\xrightarrow{s^2}B^2X\xrightarrow{\partial_{B^2X}}J(B^2X)\big)
\end{equation}
up to isomorphism of targets.

\Needspace{5\baselineskip}
\subsubsection{The pencil.}
If \(H\) has degree two, its complete system gives a finite flat
double cover \(\pi:C\to\PP^1_k\). Indeed a pencil with a base divisor
would have two sections in degree at most one. Take \(F=\pi^*\),
\(E_0=\OO,\ E_1=\OO(1)\). The Hom comparison is completeness of the pencil
and \(H^1(H)=0\). The quotient of \(\pi_*\oc\) by the unit is
\(\OO(-2)\) by Euler characteristics, and the sequence splits as modules.
The counit on any sheaf \(V\) fits in
\begin{equation}\label{one:counit}
 0\longrightarrow \sigma^*V\otimes H^{-2}
 \longrightarrow\pi^*\pi_*V\longrightarrow V\longrightarrow0,
\end{equation}
where \(\sigma\) is quadratic conjugation, possibly the identity. Locally
in a basis \(1,z\), the kernel of multiplication is freely generated on
the left by \(1\otimes z-z\otimes1\), with right action by the conjugate
root. Changing basis gives the indicated line. Right-module splitting gives the result for torsion
too. The projection formula gives compatibility with \(H\).

\Needspace{10\baselineskip}
\subsection{Sharpness from the pencil}\label{one:small}

As in genus zero put \(G_D=\oc\oplus\OO_D\) for a nonempty effective
divisor \(D\). Here \(Q=\deg D\) in Proposition~\ref{one:num}.
We may find lower bounds over \(k^s\), since finite witnesses descend
to a finite separable extension. For its projection \(p\), every object
upstairs splits off \(p^*p_*\) of itself by the diagonal summand, while
\(p_*p^*\) is a sum of copies of the identity. Applying these functors
to towers preserves the time of a fixed generator.

Take \(A=A_{\oc}\), \(B_D=(-)(D)\) with its divisor arrow and
\(X=k(R)\) for a closed point \(R\) off \(D\). Then \(AX=W[1]\), where \(W\) is the
kernel of \(\oc\otimes_k k(R)\to X\), semistable of slope \(-1\).
If \(\deg D\ge2\), both letters of \(A B_D\) are \(G_D\)-ghosts.
The first kills maps from \(\OO_D\) by disjoint support. The second
kills them by the divisor sequence and kills cohomology since
\(W(D)\) has positive slope. Their product is nonzero because the
evaluation sequence does not split and multiplication is a unit at \(R\),
hence invertible on \(\Ext^1(X,-)\). This gives time two for
\(\deg D\ge3\) by Proposition~\ref{one:num}.

\Needspace{11\baselineskip}
\begin{lemma}\label{one:double}
Suppose \(\deg(hD)=2\), \(h=1\) or \(2\). If the pencil of \(hD\) has
a fibre \(2R\) at a closed point \(R\) off \(D\), then
\(\Theta(G_D)=h+2\).
\end{lemma}
\begin{proof}
In \eqref{one:aba} take \(B=B_D^h\). The first multiplication there
is invertible on \(X\). The counit at \(X\) is the nonsplit quotient
\(\OO_{2R}\to k(R)\), since the fibre has degree two and the residue
degree over its image is one. Thus the composite \(A B_D^h A\) is nonzero.

Each letter is again a \(G_D\)-ghost. The last \(A\) kills maps from
\(\OO_D\) since its target is supported at \(R\) by \eqref{one:counit}.
For \(h=2\) the two multiplications on \(W\) separately kill
cohomology, since \(W(D)\) is acyclic. Indeed the unique section of
\(\OO(D)\) up to scalars is a unit at \(R\). The remaining checks
are as above. Proposition~\ref{one:num} gives the matching upper bound.
\end{proof}

\Needspace{7\baselineskip}
These examples also give bundle generators. If \(K_D\) is the
kernel of \(H^0(\OO_D)\otimes_k\oc\to\OO_D\), then
\(A_{\oc}(\OO_D)=K_D[1]\) and \(A_{\oc}(\oc)\simeq\oc\).
Applying Lemma~\ref{one:equiv}, shifting a summand and dualizing gives
\[
               \Theta(\oc\oplus K_D^\vee)=\Theta(G_D).
\]
Here duality preserves times by reversing towers of perfect complexes.

When \(o\) is rational, choose
\(D\in|2o|\) missing \(o\). Lemma~\ref{one:double} with \(R=o\) gives time
three. For the largest times take \(D=o,\ h=2\) if \(I=1\), or a
degree-two point \(D,\ h=1\) if \(I=2\).

\Needspace{5\baselineskip}
\subsubsection{Finding a doubled fibre.}
Put \(hD\) at infinity. The splitting of \(\pi_*\oc\) gives an equation
\[
           y^2+u(x)y=g(x),\qquad \deg u\le2,\quad\deg g\le4,
\]
with \(u,g\) viewed as binary forms of degrees two and four.
If \(2\) is invertible, complete the square. Every closed zero of the
resulting quartic is simple as a closed divisor, since a multiple zero
would put the equation in the square of the local maximal ideal.
There is a finite zero since the order at infinity is at most one.
Its fibre is \(2R\). This includes an inseparable cubic branch point
in characteristic three.

Assume now characteristic two. In the smooth case with \(I=1,\epsilon=1\),
a nonidentity point of order two over \(k^s\) supplies \(2R\sim2o\).
For a geometrically integral nonsmooth curve, choose a smooth rational
point \(o\) over \(k^s\) and consider \(|2o|\), also when \(I=2\).
Then \(u\) vanishes at infinity, whose
only preimage is smooth. If \(u\ne0\), a geometric singularity must lie over a
finite zero of \(u\). Thus \(u\) is linear in \(x\), and
\(u'(x)y=g'(x)\) makes the singularity rational over \(k^s\),
contrary to regularity.
Hence \(u=0\). The pencil is radicial, so all smooth rational \(p\)
satisfy \(2p\sim2o\). There are infinitely many such points and thus
infinitely many distinct degree-zero lines squaring to \(\oc\).
For \(I=1\) use the original \(o\) and any such \(p\ne o\).

If \(C\) is geometrically nonreduced of index two, it is nowhere
smooth, forcing \(u=0\) and \(g'=0\) by the partial derivatives.
Write \(g=a x^4+b x^2+c\), where \(a\ne0\) by the fibre at infinity.
Replacing \(y\) by \(y+\lambda x\) makes \(b\ne0\). Take a root \(r\in k^s\)
of \(aZ^2+bZ+c\). It cannot be a square, since that would give a
rational point. The fibre over \(x^2-r\) is \(2R\), as required.

\Needspace{5\baselineskip}
\subsubsection{Index two with a nontrivial two-torsion line.}
It remains in characteristic two to treat a geometrically integral
curve with a nontrivial line \(J\) over \(k^s\) satisfying \(J^2=\oc\).
This includes the nonsmooth geometrically integral case. For a degree-two
line \(L\) over \(k\) and \(s\in H^0(L)\) cutting out \(D\), put
\(H=JL\). The pencil sequence of \(H\) gives
\[
 J\xrightarrow{s}H\longrightarrow H^{-1}[1]
                     \xrightarrow{s}J^{-1}[1].
\]
These are \(G_D\)-ghosts by acyclicity of \(J\), evaluation, the divisor
sequence and heredity. Their product is the boundary of \(s^2\) for
the pencil sequence tensored by \(H\), by pullback and pushout.
Thus it is nonzero unless, under \(L^2\simeq H^2\), the section \(s^2\)
lies in the image of
\(\operatorname{Sym}^2H^0(H)\to H^0(H^2)\).

It suffices to find a geometric section whose square is outside that
image. Indeed in characteristic two the squares of a \(k\)-basis of
\(H^0(L)\) span all squares after scalar extension, so one of those
basis sections works over \(k\). Over \(\kk\) a binary quadratic splits, so membership
expresses \(2D\) as two members of \(|H|\). Neither can be \(D\), since
\(J\ne\oc\). On a smooth curve choose \(D=2a\) using surjectivity
of multiplication by two on the geometric elliptic curve. Each
member would have to be \(2a=D\), a contradiction.
In the nonsmooth case choose \(J\) so that
\(H=JL\not\simeq\OO(2o)\) geometrically and take
\(D=a+b\) avoiding the singularity. The only remaining partition is
\(2a,2b\), whereas the radicial pencil gives \(2a\sim2b\sim2o\).

\Needspace{10\baselineskip}
\subsection{A vanishing criterion for the two pairs}\label{one:count}

It remains to decide when the upper bounds of
Proposition~\ref{one:num} can be lowered by one. We return to
the pairs \(G=S\oplus T\) of \sect{one:pairs}, where \(T=k(P)\)
and \(q=\deg P\). For the rational pair \(S=\oc\) and \(P=o\).
Write \(m=Q\), so \(m=1\) for the rational pair and \(m=2\) for
the pairs in \eqref{one:normal}. Put \(A=A_S\) and \(B=A_T=(-)(P)\).
On the coordinate \(x=m\deg X/(q\rk X)\), unchanged by shifts, the actions
are
\[
                   A:x\mapsto x/(1-x),\qquad B:x\mapsto x+m .
\]

\begin{lemma}\label{one:ghostcount}
For \(m=2\), if \(ABAB\) and \(BABA\) vanish everywhere, then
\(\Theta(G)\le2\). For \(m=1\), if \(BABABA\) vanishes everywhere and
\(ABBA\) vanishes on torsion, then \(\Theta(G)\le3\).
\end{lemma}
\begin{proof}
A ghost factors through either letter. Parentheses will group two
letters through which a single ghost factors. We have
\[
             0<x<1:\ (AB),\qquad x<-m:\ (BA).
\]
In the first interval evaluation by \(S\) is injective with bundle
cokernel \(AX\), by indecomposability and positive rank. Thus
\(\Ext^1(T,X)\to\Ext^1(T,AX)\) is onto, so the residual map after \(A\)
still kills maps from \(T\). In the other interval \(BX\) has negative
slope and \(\Ext^1(S,X)\to\Ext^1(S,BX)\) is onto by the divisor
sequence. In both cases the other graded maps into the intermediate
object from the second centre vanish.

Suppose a trace cycle \eqref{one:cycle} of three ghosts for \(m=2\), or
four for \(m=1\), has nonzero trace. Start at any vertex, absorbing
each residual map into the next ghost. For \(m=1\) this excludes torsion
vertices, by \(ABBA\).

\emph{Two fixed slopes for \(m=2\).}
At a degree-zero vertex \(X\) take \((D,E)=(A,B)\), and at torsion take
\((D,E)=(B,A)\). Let \(H\) be the centre of \(D\). By Lemma~\ref{one:equiv},
\(Z=E(D(EX))\) has class \(-[X]\). The paths \(0,2,-2,0\) and \(\infty,-1,1,\infty\) show that, when \(X\)
is a sheaf, \(Z\simeq X'[1]\) for a sheaf \(X'\) with \([X']=[X]\).
We do not need \(X'\simeq X\). The sole shift is at evaluation of slope
\(2\) or \(\infty\), by negative rank. At slope one evaluation leaves
a torsion cokernel.

Factor the first ghost as \(h e_X\), where \(e_X:X\to EX\) is the
evaluation arrow. Factor the next two through \(D,E\) and move \(h\)
by naturality. The trace product becomes
\[
          X\xrightarrow{EDE} Z\xrightarrow{v}X[1],
                   \qquad v=w\circ E(D(h)).
\]
If \(v\) is not invertible, it is an \(H\)-ghost. Indeed a nonzero
map at this slope requires the same simple factor, hence equal lengths
here. A nonisomorphism kills the socle and maps into the radical,
annihilating both maps from \(H\) and, by duality, extensions from \(H\).

If \(v\) is invertible, \(h\) is split injective by equivalence.
Thus \(e_X\) is itself an \(H\)-ghost. Yet it is injective on
\(\Hom(H,X)\), after shifting \(X\) to a sheaf. For bundles this is
multiplication by the divisor section. For torsion the evaluation source
is a bundle and receives no maps from \(H=k(P)\). Hence \(\Hom(H,X)=0\), so the simple factor differs from \(H\)
and \(v\) is again an \(H\)-ghost. In either case the trace product
factors through \(EDED\), a contradiction.

\emph{The ordinary maps determine the order.}
All vertices now come from bundles. Rotate to put the unique extension
last. Every preceding ordinary ghost raises \(x\) by at least \(m\), by
factorization through \(B\) and semistability. Its source has \(x<1\),
since \(AX\) is torsion at \(1\) and a shifted bundle above \(1\).

For \(m=2\), write \(x,y,z\) for the successive bundle slopes. Then
\(x+2\le y<1\). If \(y>0\), start at \(y\) and factor through
\((AB)AB\). If \(y<0\), then \(x<-2\), so start at \(x\) and
use \((BA)BA\). The case \(y=0\) was just excluded.

For \(m=1\) there are three consecutive ordinary maps. Their first
source has \(x<-1\), since the third source has slope less than one.
Use \((BA)B(AB)A\). After \(B,A\) the slope is
\((x+1)/(-x)\in(-1,0)\), so the next \(B\) puts it in \((0,1)\).
In all cases the assumed vanishing contradicts the nonzero trace.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The smooth case without separable two-torsion}\label{one:smooth}

Work over \(k'=k^s\). Suppose \(C\) is smooth with \(\epsilon=0\), so
the characteristic is two. Choose a rational origin \(o\) by smoothness.
Let \(D=2o\), or let \(D\) be an effective divisor of degree two
with no rational half, meaning that \(D\not\sim2p\) for every
\(p\in C(k')\). Use \(H=\OO(D)\), its section \(s\),
\(A=A_{\oc}\) and \(B=(-)\otimes H\). The involution in \eqref{one:counit}
sends \(p\) to the point of class \(D-p\) by the fibre description.
It is nontrivial since multiplication by two is finite.

\begin{proposition}\label{one:smoothvanish}
Both \(ABAB\) and \(BABA\) vanish everywhere over \(k'\), and \(ABA\)
vanishes on torsion.
\end{proposition}
\begin{proof}
By \eqref{one:counit} the common map \eqref{one:baba} is \(z_V:V\to\sigma^*V[1]\).
If nonzero, it stays nonzero on replacing an indecomposable \(V\)
by \(AV\) or \(BV\). Indeed write \(ABAB=g a_V\) and choose \(h\)
with \(\tr(hg a_V)\ne0\). Rotation gives
\(0\ne a_V[1]hg=\pm A(h)a_Yg\), where \(Y\) is the target of \(g\).
Thus \(BABA\) is nonzero on \(AV\). Start with \(BABA\) for \(BV\).

The moves \((r,d)\mapsto(r-d,d),(r,d+2r)\) admit inverses up to sign
by positive words, since four alternating moves give \(-1\).
Reduce \(|r|\) to at most \(|d|/2\), then \(|d|\) to at most \(|r|\).
This decreases \(|d|\) unless a coordinate vanishes, leaving
only torsion and degree zero. We can check each individual map over
\(\kk\) by faithful flatness. We need only test maps on objects
defined over \(k'\).

\emph{Torsion.}
An indecomposable becomes \(\OO_{np}\) at a single geometric point,
since all finite extensions of \(k'\) are purely inseparable. Off the
fixed locus the Ext group in \eqref{one:aba} vanishes. At a fixed point a
cyclic sheaf of length \(2j\) is \(\pi^*\OO_{j\pi(p)}\), so the counit
splits. Odd length forces \(p\) rational over \(k'\), hence \(D=2o\)
and \(p=o\) by \(\epsilon=0\). Multiplication by \(s\) then factors
through the even-length quotient \(\OO_{(n-1)p}\), taken as zero for
\(n=1\). Naturality kills \eqref{one:aba}, hence also \eqref{one:baba}.

\emph{Degree-zero bundles.}
For \(B_o=(-)(o)\) the equivalence \(B_o\circ A\circ B_o\)
sends \((r,d)\) to \((-d,r)\) and commutes with base change. It takes
indecomposable \(V\) of degree zero to shifted cyclic torsion, so
\(V_{\kk}\) stays indecomposable. Over \(\kk\) it takes stable bundles
of degree zero to shifted skyscrapers by their scalar endomorphisms,
so those bundles are lines.

Let \(J\) be the common geometric line factor of \(V\), of multiplicity
\(n\). Since \(\sigma^*J=J^{-1}\), duality kills \(z_V\) unless
\(J^2\simeq\OO\). Fix \(\sigma^*J\simeq J\). Every
\(h:\sigma^*V\to V\) over \(\kk\) respects the socle filtrations and
acts by one scalar \(c\) on all corresponding factors. Indeed adjacent
factors form a nonsplit self-extension. Its class is fixed by \(\sigma^*\),
an involution on the line \(H^1(\OO)\) in characteristic two, so
compatibility equates adjacent scalars. Hence
\begin{equation}\label{one:parity}
                   \tr(h[1]z_V)=n c\,\tr(z_J).
\end{equation}
Indeed, pullback along \(s^2\) of \eqref{one:counit} twisted by \(H^2\)
gives an extension filtered by the extensions on \(J\), by exactness in \(V\). Lift local bases adapted
to the filtration at each step. The differences of these local splittings
are upper triangular with diagonal entries representing \(z_J\).
Compose with \(h\) and take matrix trace followed by \(H^1(\OO)\to\kk\).

For even \(n\) the trace is zero. For odd \(n\), \(J=\det V_{\kk}\)
descends to \(k'\), so \(J=\OO\) by \(\epsilon=0\). But \(z_{\OO}=0\)
by the initial evaluation in \(ABAB\). Nondegeneracy proves the claim.
\end{proof}

\Needspace{5\baselineskip}
\subsubsection{Returning to the two normalized pairs.}
In the rational case put \(B_o=(-)(o)\) and use \(D=2o\).
The sequences \(AB_o A\) and \(B_o A B_o\) give isomorphic arrows.
Indeed move the initial \(A\)-arrow through the next
two arrows by naturality. It becomes the image of that arrow under
\(A\circ B_o\). This equivalence sends \(\oc\) to \(k(o)\), by
evaluation of the unique section of \(\OO(o)\). It therefore carries
the evaluation arrow at \(\oc\) to the one at \(k(o)\), as required.
Thus \(B_o A B_o A B_o A\)
becomes \(B_o^2 A B_o^2 A\), zero by Proposition~\ref{one:smoothvanish}.
The same proposition gives \(A B_o^2 A=0\) on torsion. These vanishings
descend to the original field by faithful base change.
Lemma~\ref{one:ghostcount} gives
time at most three.

In the index-two case \(D=P\) has no half over \(k^s\).
Indeed a point \(p\in C(k^s)\) with \(2p\sim D\) would be unique
because \(\epsilon=0\), hence Galois invariant and rational over \(k\).
For \(S=\oc\), Proposition~\ref{one:smoothvanish} gives both four-letter
vanishings directly. In the rank-two case the dichotomy of
Section~\ref{one:pairs} gives \(S_{k^s}=M^{\oplus2}\). Evaluation over
the matrix algebra is evaluation at \(M\) by matrix units. Tensor
by \(M^{-1}\) to reduce to the same two vanishings. The arrows on the
original objects vanish by faithful base change. Apply
Lemma~\ref{one:ghostcount} over \(k\), where \(k(P)\) is simple,
to get time at most two.

\Needspace{10\baselineskip}
\subsection{Geometrically nonreduced curves of index at least three}\label{one:high}

It remains to treat \(q=I\ge3\). A time above two forces the rank-two case of
\eqref{one:normal}. By Section~\ref{one:pairs}, \(\Delta=\End S\) is then a
field with
\[
 \operatorname{char} k=2,\qquad \Delta^2\subset k,\qquad
 [\Delta:k]=2q,\qquad [K\Delta:K]=2 .
\]

\Needspace{5\baselineskip}
\subsubsection{Recovering the cover from the sections.}
Choose \emph{any} point \(P\) of degree \(q\) and
\(t\in V\ssm k\), where \(V=H^0(\OO(P))\).
The scheme \(Y=(C_\Delta)_{\mathrm{red}}\) is integral with function
field \(K\Delta\), and its finite projection \(f:Y\to C\) is flat of
degree two by regularity of the base. The divisor \(f^*P\) has degree
\(2q/[\Delta:k]=1\) over \(\Delta\). Thus \(t\) has a single simple pole
on \(Y\) and defines a finite degree-one map to \(\PP^1_\Delta\).
This is an isomorphism by normality of the target. In particular every
\(v\in V\) is linear in \(t\) over \(\Delta\). Squaring gives the middle
condition of \eqref{one:test}, and the field \(L\) there lies in \(\Delta\).

We claim that \(V\) generates \(K\) over \(k\), independently
of the existence of \(S\). Complete \(1,t\) to a basis \(1,t,v_1,\ldots,v_{q-2}\)
of \(V\). The residues of \(1,v_1/t,\ldots,v_{q-2}/t\) at \(P\) are
independent over \(k\), since the kernel of \(v\mapsto(v/t)(P)\) on \(V\)
is \(k\). They therefore give \(q-1\) independent elements over \(k(t)\).
Scale a putative relation by a power of \(t\) until all coefficients are regular
at infinity and some coefficient is a unit, then reduce at \(P\).
Since the pole divisor of \(t\) is \(P\), we have \([K:k(t)]=q\).
Thus \([k(V):k(t)]\ge q-1>q/2\), forcing \(K=k(V)\).

It follows that \(K\subset L(t)\subset\Delta(t)\). The last field has
degree two over \(K\), and \(L(t)\ne K\) since equality would give
\(L=k\) and \(q=1\). Hence \(L=\Delta\) by taking constants. This proves
all of \eqref{one:test}. Conversely, if \eqref{one:test} holds, the very same
generation argument gives \(K\subset L(t)\), since each square root is
unique. Now \([L(t):K]=2q/q=2\). Applying the degree-one argument to
\((C_L)_{\mathrm{red}}\) gives the required cover
\[
 f:Y=\PP^1_L\longrightarrow C,\qquad f^*\OO(P)\simeq\OO_Y(1).
\]
The necessity argument recovers the same field from any such \(P,t\).

\Needspace{5\baselineskip}
\subsubsection{The normalized pair.}
A degree-zero rank-two bundle with the indicated \(L\)-action is an
\(\OO_{C_L}\)-module. At the generic point the residue field
of \(K\otimes_k L\) has degree two over \(K\). The generic module
has dimension two, so it is simple and the nilradical kills it. The same holds everywhere by torsion freeness. The bundle thus comes from a rank-one
torsion-free sheaf of Euler characteristic zero on \(Y\), necessarily
\(\OO_Y(-1)\). Conversely set
\[
        S=f_*\OO_Y(-1),\qquad U=f_*\OO_Y=S(P),\qquad M=U/\oc.
\]
The kernel of the surjection \(f^*S\to\OO_Y(-1)\) is \(\OO_Y(1)\)
by degrees, as \(\deg S=0\) by Euler characteristic. Adjunction gives
\(\End(S)=L\). Thus \(S\) is stable. The same sequence and
\(\gHom_Y(\OO(1),\OO)=0\) give the Hom comparison of Lemma~\ref{one:two}
for \(F=f_*,\ E_0=\OO_Y(-1),\ E_1=\OO_Y\).

\Needspace{5\baselineskip}
\subsubsection{The remaining obstruction.}
The unit is locally a summand, so \(M\) is a line of degree \(2q\).
Dualize the unit and twist by \(2P\). With \(N=M^{-1}(2P)\) the sequence is
\begin{equation}\label{one:dualunit}
 0\longrightarrow N\longrightarrow U^\vee(2P)
     \xrightarrow{\lambda\mapsto\lambda(1)}\OO(2P)\longrightarrow0.
\end{equation}
Write \(\delta_P\) for its boundary on sections and \(s_P\) for the
section cutting out \(P\).
For \(F=f_*\), the counit \(FRX\to X\) is
\(U^\vee\otimes X\to X\), evaluation at \(1\), by finite flat adjunction.
Equations \eqref{one:aba}--\eqref{one:baba} show that both four-letter maps
are precisely
\[
         \id_X\otimes\delta_P(s_P^2):X\longrightarrow X\otimes N[1].
\]
If \(\delta_P(s_P^2)=0\), Lemma~\ref{one:ghostcount} gives time at most two.

If \(\delta_P(s_P^2)\ne0\), take \(X=\oc\). Since
\(\gHom(S,\oc)=0\), the initial \(A\)-arrow is invertible, leaving
three arrows
\[
 \oc\xrightarrow{s_P}\OO(P)\xrightarrow{a_S} A_S(\OO(P))
       \simeq M^{-1}(P)[1]\xrightarrow{s_P}N[1].
\]
For the middle identification use \eqref{one:aba} on \(\oc\), where
the first \(A\) is invertible. These are
\(G\)-ghosts for \(G=S\oplus k(P)\). The outer arrows kill point
maps and their respective source and target are orthogonal to \(S\)
by stability and rank. The middle one kills maps from \(S\) by
evaluation and maps from the point by heredity. Their product is
nonzero, so \(\Theta(G)=3\) by Proposition~\ref{one:num}.

It remains to allow every degree-\(q\) point in \eqref{one:normal}.
The image on global sections in \eqref{one:dualunit} is exactly \(W_P\).
Indeed \(U\) is generated over \(\oc\) by \(L\), since
\(Y\hookrightarrow C_L\) is a closed immersion. Hence a generic
functional is regular with poles bounded by \(2P\) exactly when it
maps \(L\) into \(V_2\).
If \(R\ne P\) has degree \(q\), then \(f^*R\) is an \(L\)-point with
coordinate \(\alpha\in L\). The function
\((t-\alpha)^2=t^2+\alpha^2\in K\) has divisor \(2R-2P\), as seen
after finite pullback. Thus the section to be tested for \(R\), in
the trivialization at \(P\), is \(t^2+\alpha^2\), with \(\alpha^2\in k\).
Conversely \(1\) and \(t^2\) occur, from \(P\) and the zero of \(t\)
as a section of \(\OO(P)\). This proves the test and its independence
of choices.

\Needspace{10\baselineskip}
\subsection{Conclusion and the complex elliptic case}\label{sec:point-levels}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Time zero is impossible by \sect{sec:sheaf-facts}. Sections~\ref{one:pairs}
and~\ref{one:small} supply one and two. For \(I=1\) a double point
gives three. By Proposition~\ref{one:num}, four is the only further
possibility and requires \(Q=1\), hence a rational point.
Section~\ref{one:small} realizes four in the indicated cases and
\sect{one:smooth} excludes it in the remaining one.

For \(I>1\), three requires a pair in \eqref{one:normal}.
Sections~\ref{one:small} and~\ref{one:smooth} decide the case \(I=2\).
For \(I\ge3\) the rank-two argument of \sect{one:pairs} leaves
only geometrically nonreduced curves in characteristic two,
settled by \sect{one:high}.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:elliptic}
On a complex elliptic curve \(C\) with origin \(p\),
\(\Theta(\oc\oplus k(p))=\udim(C)=4\). This realizes the upper
endpoint of \cite[Theorem~6.6]{BFK}.
\end{corollary}
\begin{proof}
The double cover defined by \(|2p|\) has four ramification points
by Riemann--Hurwitz. Take one \(z\ne p\). Then \(2z\sim2p\),
so Lemma~\ref{one:double} applies with \(D=p\) and \(h=2\).
\end{proof}

\Needspace{8\baselineskip}
\subsubsection{Levels of a fixed skyscraper sheaf.}
Let \(C\) be a smooth connected complex projective curve and
\(z\in C(\C)\). For genus at least two, Theorem~\ref{thm:pointed}
gives every nonnegative level for \(k(z)\). In the two bounded
genera, adjoining \(k(z)\) to a strong generator gives level zero.
A bundle of time one gives level one, since a nonzero torsion
sheaf cannot be a summand of a sum of shifts of a bundle.
In genus zero such a bundle is \(\oc\oplus\OO(-1)\), and
Proposition~\ref{prop:zero} gives level two by taking \(D\) off \(z\).
In genus one choose \(p\ne z\) with \(2p\sim2z\). Then
\[
         \ell_{G_p}(k(z))=4,\qquad
         \ell_{G_{2p}}(k(z))=3,\qquad
         \ell_{G_{3p}}(k(z))=2.
\]
The ghosts of \sect{one:small} start at \(k(z)\) in each case, and
the generation times give the matching upper bounds.

\Needspace{4\baselineskip}
\subsubsection*{Acknowledgements.}
I used OpenAI's ChatGPT as an aid in exploring mathematical arguments
and preparing the manuscript. I also used Anthropic's Claude to review
an earlier draft. I take full responsibility for the mathematical
content and the final text.

\Needspace{5\baselineskip}
\phantomsection

\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setstretch{1}
\interlinepenalty=10000
\setlength{\parskip}{0.5pt}
\setlength{\itemsep}{0.5pt}
\setlength{\parsep}{0pt}

\bibitem{Atiyah}
M.~F. Atiyah,
\emph{Vector bundles over an elliptic curve},
Proc. London Math. Soc. (3) \textbf{7} (1957), 414--452.

\bibitem{ABIM}
L.~L. Avramov, R.-O. Buchweitz, S.~B. Iyengar, and C.~Miller,
\emph{Homology of perfect complexes},
Adv. Math. \textbf{223} (2010), 1731--1781.

\bibitem{BF}
M.~Ballard and D.~Favero,
\emph{Hochschild dimensions of tilting objects},
Int. Math. Res. Not. IMRN (2012), no.~11, 2607--2645.

\bibitem{BFK}
M.~Ballard, D.~Favero, and L.~Katzarkov,
\emph{Orlov spectra: bounds and gaps},
Invent. Math. \textbf{189} (2012), 359--430.
\href{https://doi.org/10.1007/s00222-011-0367-y}{doi:10.1007/s00222-011-0367-y}.
Citations use the numbering of the published version.

\bibitem{BalmerSchlichting}
P.~Balmer and M.~Schlichting,
\emph{Idempotent completion of triangulated categories},
J. Algebra \textbf{236} (2001), 819--834.

\bibitem{Beilinson}
A.~A. Beilinson,
\emph{Coherent sheaves on \(\PP^n\) and problems of linear algebra},
Funct. Anal. Appl. \textbf{12} (1978), 214--216.

\bibitem{BVdB}
A.~Bondal and M.~Van den Bergh,
\emph{Generators and representability of functors in commutative
and noncommutative geometry},
Mosc. Math. J. \textbf{3} (2003), 1--36.

\bibitem{BK}
I.~Burban and B.~Kreussler,
\emph{Derived categories of irreducible projective curves of arithmetic genus one},
Compos. Math. \textbf{142} (2006), 1231--1262.

\bibitem{CardosoLadder}
N.~F. Cardoso,
\emph{Ladder generators and Orlov spectra},
\href{https://hexagonmath.org/2612.02282v1}{Hexagon 2612.02282v1}, 2026.

\bibitem{CardosoII}
N.~F. Cardoso,
\emph{Vector bundle generators and Orlov's conjecture},
\href{https://hexagonmath.org/2612.02794v1}{Hexagon 2612.02794v1}, 2026.

\bibitem{CK}
X.-W. Chen and H.~Krause,
\emph{Introduction to coherent sheaves on weighted projective lines},
\href{https://arxiv.org/abs/0911.4473v3}{\mbox{arXiv:0911.4473v3}}, 2010.

\bibitem{Christensen}
J.~D. Christensen,
\emph{Ideals in triangulated categories: phantoms, ghosts and skeleta},
Adv. Math. \textbf{136} (1998), 284--339.

\bibitem{EL}
A.~Elagin and V.~A. Lunts,
\emph{Thick subcategories on curves},
Adv. Math. \textbf{378} (2021), 107525.

\bibitem{FaveroHuang}
D.~Favero and J.~Huang,
\emph{Rouquier dimension is Krull dimension for normal toric varieties},
Eur. J. Math. \textbf{9} (2023), Paper No.~91.

\bibitem{Gabriel}
P.~Gabriel,
\emph{Des cat\'egories ab\'eliennes},
Bull. Soc. Math. France \textbf{90} (1962), 323--448.

\bibitem{HHL}
A.~Hanlon, J.~Hicks, and O.~Lazarev,
\emph{Resolutions of toric subvarieties by line bundles and applications},
Forum Math. Pi \textbf{12} (2024), e24.

\bibitem{HN}
G.~Harder and M.~S. Narasimhan,
\emph{On the cohomology groups of moduli spaces of vector bundles on curves},
Math. Ann. \textbf{212} (1975), 215--248.

\bibitem{Jouanolou}
J.-P. Jouanolou,
\emph{Th\'eor\`emes de Bertini et applications},
Progress in Mathematics \textbf{42}, Birkh\"auser, Boston, 1983.

\bibitem{Kapranov}
M.~M. Kapranov,
\emph{On the derived categories of coherent sheaves on some homogeneous spaces},
Invent. Math. \textbf{92} (1988), 479--508.

\bibitem{Kelly}
G.~M. Kelly,
\emph{Chain maps inducing zero homology maps},
Proc. Cambridge Philos. Soc. \textbf{61} (1965), 847--854.

\bibitem{Kleiman}
S.~L. Kleiman,
\emph{The Picard scheme}, in \emph{Fundamental algebraic geometry},
Math. Surveys Monogr. \textbf{123}, Amer. Math. Soc., Providence, RI,
2005, 235--321. We use the numbering of the preprint
\href{https://arxiv.org/abs/math/0504020}{\mbox{arXiv:math/0504020}}.

\bibitem{Neeman}
A.~Neeman,
\emph{Strong generators in \(\mathbf D^{\mathrm{perf}}(X)\) and
\(\mathbf D^b_{\mathrm{coh}}(X)\)},
Ann. of Math. (2) \textbf{193} (2021), 689--732.

\bibitem{OlanderQA}
N.~Olander,
\emph{The Rouquier dimension of quasi-affine schemes},
\href{https://arxiv.org/abs/2108.12005}{\mbox{arXiv:2108.12005}}, 2021.

\bibitem{Olander}
N.~Olander,
\emph{Ample line bundles and generation time},
J. Reine Angew. Math. \textbf{800} (2023), \mbox{299--304}.

\bibitem{Orlov}
D.~Orlov,
\emph{Remarks on generators and dimensions of triangulated categories},
Mosc. Math. J. \textbf{9} (2009), 143--149.

\bibitem{OrlovDG}
D.~Orlov,
\emph{Smooth and proper noncommutative schemes and gluing of DG categories},
Adv. Math. \textbf{302} (2016), 59--105.

\bibitem{Rouquier}
R.~Rouquier,
\emph{Dimensions of triangulated categories},
J. K-Theory \textbf{1} (2008), 193--256. Erratum, ibid., 257--258.

\bibitem{ST}
P.~Seidel and R.~Thomas,
\emph{Braid group actions on derived categories of coherent sheaves},
Duke Math. J. \textbf{108} (2001), 37--108.

\bibitem{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project}, \url{https://stacks.math.columbia.edu}.

\bibitem{Thomason}
R.~W. Thomason,
\emph{The classification of triangulated subcategories},
Compositio Math. \textbf{105} (1997), 1--27.
\end{thebibliography}
\end{document}